\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,xcolor,booktabs,fancyhdr}
\definecolor{ink}{HTML}{12364A}
\definecolor{sea}{HTML}{00665B}
\definecolor{quiet}{HTML}{465C6A}
\usepackage[unicode,bookmarksnumbered,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Exact complexity of quantum correlation membership on one rational quadratic curve},
pdfauthor={Ahmet Duman}}
\newcommand{\drafttitle}{Exact complexity of quantum correlation membership on one rational quadratic curve}
\newtheorem{theorem}{Theorem}
\newtheorem*{readerclaim}{Proposition (return and distance)}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb{E}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\qa}{\mathrm{qa}}
\newcommand{\qc}{\mathrm{qc}}
\newcommand{\qs}{\mathrm{qs}}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{uniondisplay}{222A}
\pdfglyphtounicode{intersectiondisplay}{2229}
\pdfglyphtounicode{circleplusdisplay}{2295}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{uniontext}{222A}
\pdfglyphtounicode{intersectiontext}{2229}
\pdfglyphtounicode{circleplustext}{2295}
\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdfsubject={Version 2 of Hexagon 2612.04833}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{\drafttitle}{maintitle}
\begin{center}
{\color{ink}\LARGE\bfseries Exact complexity of quantum correlation\\[3pt] membership on one rational quadratic curve\par}
\vspace{8pt}
{\large Ahmet Duman\par}
\vspace{3pt}
{\small\color{quiet}Preprint \quad Version 2 \quad 20 December 2026\par}
\end{center}
\begin{abstract}
On a single rational quadratic curve of synchronous binary
tables, membership is \(\Sigma^0_1\)-complete for finite quantum
correlations, \(\Pi^0_2\)-complete for their closure and
\(\Pi^0_1\)-complete for commuting correlations. The reductions
control membership in the neighbouring models. All marginals are fixed and all but
one are fair. The remaining bias can be arbitrarily small,
whereas complete fairness permits a positive semidefinite test.
A finite program encoded in the parameter enforces a game on a
common nonzero subspace. We also study a fixed binary game with
independent questions. At the uniform law, the right derivative
of its optimal score along a rational line can have Turing
degree \(0''\), even when a finite strategy attains a rational
optimum there. Changing just two question probabilities by
\(\pm t/M\) suffices. For this game with \(M\) questions,
no algorithm estimates the new value with error \(o(t)\).
\end{abstract}

\section{Three membership problems}

A synchronous table \(p(a,b\mid x,y)\) gives zero probability to
unequal answers when \(x=y\). Write \(C_q^s,C_{\qs}^s,C_{\qa}^s,C_{\qc}^s\)
for the synchronous parts of the finite tensor, spatial tensor,
closure of finite tensor, and commuting correlation sets.
In a tensor model each player measures one factor of a shared
state. The spatial model allows infinite-dimensional factors.
In a commuting model the two players' measurements act on a
common space and commute across players. Closure is Euclidean
in the entries.

\paragraph{Main result (Theorems~\ref{thm:fixed} and~\ref{thm:bias}).}
For every \(\delta>0\) one can fix a finite number of binary
questions and three rational arrays so that on the single curve
\[
      p_\theta=M_0+\theta M_1+\theta^2 M_2,\qquad 0\le\theta\le1,
\]
the following problems are complete under computable many-one
reductions. The input is a rational \(\theta\), or the corresponding
rational table. Each row has its own reduction and its own promise.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Membership test & Class & Promise on every output in that row\\
\midrule
\(C_q^s=C_{\qs}^s\) & \(\Sigma^0_1\) & \(p_\theta\in C_{\qa}^s\)\\
\(C_{\qa}^s\) & \(\Pi^0_2\) & \(p_\theta\in C_{\qc}^s\setminus C_q^s\)\\
\(C_{\qc}^s\) & \(\Pi^0_1\) & \(p_\theta\notin C_{\qa}^s\)\\
\bottomrule
\end{tabular}
\end{center}
Throughout the real interval the tables are symmetric, synchronous
and nonsignalling with positive semidefinite question--answer
matrices. All questions have fair marginals except one with a
fixed nonzero bias less than \(\delta\). For \(x\ne y\), every
entry lies within \(\delta\) of \(1/4\). The alphabet is fixed
once \(\delta\) is chosen. The rational input precision is unbounded.

\clearpage
\subsection*{How a game is recovered from one table}
Here \(\Sigma^0_1\) means recursively enumerable, \(\Pi^0_1\) means
co-recursively enumerable, and a \(\Pi^0_2\) predicate has the form
\(\forall k\,\exists l\ R(k,l)\) with \(R\) computable.
Starting with the appropriate game in Section~\ref{sec:complexity},
read the steps below from top to bottom to construct the instance.
Read upwards to extract a perfect game solution in the same tracial
class from any realization. In the closure model the forbidden
probabilities vanish in the limit.

\begingroup\small
\setlength{\tabcolsep}{0pt}
\begin{center}
\begin{tabular}{@{}p{.465\linewidth}@{\hspace{.055\linewidth}}p{.48\linewidth}@{}}
\toprule
\textbf{Construction} & \textbf{What a realization forces}\\
\midrule
\textbf{1. Digits.} Encode the explicit list of measurements and
forbidden pairs as a finite base-sixteen fraction \(\theta\).
Only the game description enters this step.
&
Two trace identities give \(\tau(ER)\ge\theta^2>0\). Every
visit to address \(i\) reads the same projection on \(ER\).
The partial sums enforce all the tests there
(Lemma~\ref{lem:clock}).\\[7pt]
\textbf{2. Products.} Use graph projections in three equivalent
corners for the letters and prefixes of each word. Rescale
each equation by a fixed rational.
&
A triangle of projections reads ordered multiplication in
its \((1,3)\) block. Identifying the corners recovers the
original equations (Lemma~\ref{lem:affine}).\\[7pt]
\textbf{3. Probabilities.} Compute the entries from a
classical law. If a solution exists, compensation on unmarked
patterns realizes the same entries.
&
A fourth moment fixes the weight of the all-positive pattern.
Two positive sums compress to opposite multiples of each row
on that one pattern (Section~\ref{sec:fixed}).\\[7pt]
\textbf{4. Marginals.} Pad the questions with a classical
partition. Leave the exceptional question unchanged while
changing the basis of the others.
&
Inverting the basis gives the padded table. Pairings determine
the contribution outside the exceptional projection, so its
corner gives back the old table (Section~\ref{sec:bias}).\\
\bottomrule
\end{tabular}
\end{center}
\endgroup

\paragraph{Why exact input matters.}
Consider two questions with outcomes indexed \(0,1\) and \(2,3\).
A prohibition on \((0,0)\) forces outcome \(1\) at the first
question. Adding \((0,2)\) permits a deterministic strategy.
Adding \((1,1)\) instead rules out even a commuting one.
Appendix~\ref{sec:count} gives their codes and proves
\[
 p_{\theta_+}\in C_q^s,\quad p_{\theta_-}\notin C_{\qc}^s,\quad
 \|p_{\theta_+}-p_{\theta_-}\|_\infty<1.52\cdot10^{-27}.
\]
These two instances illustrate precision. The promised reductions
above require other games. One implementation with the exceptional
marginal \(10/21\) uses \(539\,618\) questions. This is an upper
bound. A different choice of rows reduces it to \(383\,533\)
(Appendix~\ref{sec:count}). Converting an explicit game takes polynomial time in its
expanded description. Listing the tests of a succinct verifier
can itself be much more expensive.

\subsection*{Relation to previous work}
Fu, Miller and Slofstra \cite[Theorem 1.1 and pp.~6--7]{fms}
prove undecidability for sufficiently large fixed alphabets over
real algebraic inputs in the closure and commuting models.
They already obtain \(\Pi^0_1\)-completeness in the commuting
case. Their proof uses a finite list of candidate tables and
oracle queries \cite[Proposition 7.1 and Theorem 7.2]{fms}.
Russell's binary encoding \cite[Propositions 3.3--3.4]{russell}
applies to their synchronous tables. Here each instance yields
one rational table. In the closure case we reach the
\(\Pi^0_2\) upper bound. Section~\ref{sec:complexity} explains
how padding and the unrestricted upper bound give the result for
larger fixed alphabets in the original conjecture.

\paragraph{Closely related constructions.}
Choi~\cite[Theorem 1]{choicurve} states the same
fixed-alphabet \(\Pi^0_2\) closure classification conjectured by
Fu, Miller and Slofstra, with commuting membership promised.
Only two joint probabilities move on a rationally parametrized
ellipse with \(1\,757\) questions. The polynomial variant
in~\cite[Sections 12--13]{choicurve} has \(1\,377\) questions,
three moving joints and degree two. Choi also treats a single
nonfair marginal and the obstruction for affine lines
\cite[Theorems 1 and 3, Section 13]{choicurve}.
Thus even the polynomial restriction has a close precedent.
Our construction gives explicit reductions for the three rows of
the opening table on one curve, together with the stated promises
and uniform bounds on the entries.

Choi's graph hardness input \cite[Lemma 2]{choicurve} invokes
Mousavi, Nezhadi and Yuen \cite[Lemma 6.7]{mny}. We can
supply this input independently, including the commuting
promise, using the games of Section~\ref{sec:complexity}.
Harris~\cite[Corollary 4.7]{harrisgraph} converts a synchronous
game with at least three answers to a single graph whose
three-colourability is equivalent to perfect play in each
of the three models. Pad with forbidden answers if necessary,
as in \cite[Lemma 2]{choicurve}. A forbidden self-pair can be replaced by
forbidding the outcome against every answer of a fresh dummy
question. Summing over its answers forces the same zero marginal.
Choi's graph encoding
\cite[Lemma 4 and Section 7.1]{choicurve} treats finite and
general tracial solutions as well as matrix limits. Combining
these steps with our source games gives another route to the three hardness
tests on the ellipse. This deduction uses the ordinary graph
encoding throughout. The variant that guarantees a commuting
solution on the whole ellipse would lose the last test.

There is also a more general route to simultaneous classifications.
Choi~\cite[Theorem A]{choisections} realizes prescribed nested
convex sets, subject to effective descriptions, as rational
coordinate sections in the finite, spatial, closure and commuting
models. For example, subdivide the points
\((t,t^2)/2\), \(t=1/(n+2)\), into three lists by \(n\bmod3\).
In each model include the origin and take the convex hull after
the following selection. In the finite and spatial models use
only the first list, filtered by a \(\Sigma^0_1\)-complete set.
In the closure use the entire first list and the second filtered
by a \(\Pi^0_2\)-complete set. In the commuting model include
the first two lists and the third filtered by a
\(\Pi^0_1\)-complete set. The finite hull is an enumerable union
of compact rational polytopes, hence also lightface analytic.
The other two hulls are effectively closed relative to the halting
set and without an oracle, respectively. Indeed remove enumerated
rejections from finite prefixes and enclose the tail in a shrinking
rational box about the origin. The resulting outer hulls converge
to the selected hulls. Tangents expose the sampled points.
Applying Choi's theorem gives the three tests on a quadratic
curve in a general binary scenario. Full synchrony and the
marginal bounds require additional arguments.

A quadratic slice already appears in Gao, Ji and Liu
\cite[equations (2)--(4) and Theorem 1]{gjl}. On their
four-question slice, for \(1<\alpha<2\) all three models accept
exactly \(\alpha=2-2/m\) for integers \(m\ge3\), a decidable
condition on rational inputs. Gao, Yu and Zhi \cite{gyz}
separate the synchronous closure and commuting models with eight
binary questions. Our construction uses considerably more
questions. Yang and Qian \cite[Theorem 8.5]{yq} give a quadratic
family on a Bell maximizing face with finite realizations at exactly
the rational parameters in an interval. The reader used here
instead forces every positive commuting parameter to be isolated
(Section~\ref{sec:return}). Proposition~\ref{prop:line} explains why degree two
is necessary for the stated many-one completeness.

Mastel and Slofstra \cite[Proposition 9.12 and Remark 9.13]{ms}
convert perfect play of a Boolean constraint system with full
question support to membership of a specified table simultaneously
for \(q,\qa,\qc\). See Paddock and Slofstra \cite[p.~14]{paddock}
for the passage from synchronous game algebras to Boolean constraints.
Corollary 9.16 of \cite{ms} gives a constant score gap for a
growing scenario. Chen and Zhao \cite[Theorem 4.2]{cz} prescribe
a binary correlation for a unitary presentation admitting a
trace. In the commuting reduction even that trace may fail to
exist. Our table remains valid probability data in that case.
Section~\ref{sec:fixed} compares normalization of the coefficients.

\subsection*{A separate denominator bound}
\begin{theorem}\label{thm:membership}
With a variable number of binary questions the three rational
membership tests in the opening table have the same completeness
classes and promises. The tables are symmetric, synchronous and
nonsignalling, with positive semidefinite question--answer matrices.
For each fixed \(\delta>0\), entries at distinct questions lie
within \(\delta\) of \(1/4\), and a polynomial in the number of
questions bounds the common denominator.
\end{theorem}
The proof uses the direct encoding in Theorem~\ref{thm:parity}.
The growing construction makes no one-bias assertion.
Theorem~\ref{thm:stable} concerns this version with a shrinking
gap. Sections~\ref{sec:free} and~\ref{sec:cones} treat free games
and matrix factorizations. Appendix~\ref{sec:oneface} studies a
different input convention with an exact linear constraint.

\paragraph{Changing the question law.}
Theorem~\ref{thm:free} varies a probability vector in a fixed
game. Theorem~\ref{thm:path} and Corollary~\ref{cor:firstorder} isolate one line.
In one game a finite strategy exactly optimizes the
uniform score. Shift probability \(t/M\) from one of its \(M\)
questions to another. Keeping the old strategy costs at most
\(O(t)\), yet no algorithm can estimate the new optimum with
error \(o(t)\), even along a computable sequence of positive
rational perturbations tending to zero. We characterize the
right derivatives at the uniform distribution up to positive
rational affine rescaling. The proof of this last result uses
the fixed face of~\cite[Theorem 1 and Section 7]{forcedpaper}.

\section{A common formulation by projections}\label{sec:models}

Let \(i=(x,a)\) index an outcome of a question. The following
operator formulation will be used throughout. For each question \(x\)
take projections \(F_{x,a}\) summing to \(I\), and set
\begin{equation}\label{eq:gamegram}
               P_{ij}=\tau(F_iF_j).
\end{equation}
Positivity and the sum constraint imply orthogonality within a
question. Indeed compression of \(\sum_{b\ne a}F_{x,b}=I-F_{x,a}\)
to \(F_{x,a}\) makes a sum of positive operators zero.

We may take the following algebras with faithful tracial states.
\begin{enumerate}
\item For \(q\), use a finite direct sum of matrix algebras.
\item For \(\qa\), use a tracial ultraproduct of such algebras,
with one free ultrafilter on the positive integers fixed throughout.
\item For \(\qc\), use any unital \(C^*\)-algebra with a faithful trace.
\end{enumerate}
The equivalences for \(q\) and \(\qc\) follow from
Paulsen et al.\ \cite[Corollary 5.6]{psstw}. Quotienting by the
zero-trace ideal gives faithfulness. Kim, Paulsen and Schafhauser
\cite[Theorems 3.6 and 3.10]{kps} prove
\(C_{\qa}^s=\overline{C_q^s}\) and \(C_{\qs}^s=C_q^s\).
We give the elementary ultraproduct details needed to use their
closure statement.

\begin{lemma}\label{lem:corners}
The above description of \(C_{\qa}^s\) is equivalent to
\(\overline{C_q^s}\). All three classes of algebras allow finite
direct sums with strictly positive probability weights and
compression to any nonzero projection with renormalized trace.
The same descriptions hold for correlations required to vanish
on any prescribed list of entries. In the closure case the zeros
are required in the limiting table. The finite approximants
remain synchronous but need only approach the additional zeros.
\end{lemma}
\begin{proof}
Write \(\mathcal U\) for the chosen ultrafilter.
Given finite-dimensional algebras with faithful tracial states
\(\tau_l\), quotient the algebra of uniformly operator-norm-bounded
sequences by the closed two-sided ideal
\[
    \big\{(A_l):\lim_{\mathcal U}\tau_l(A_l^*A_l)=0\big\}.
\]
The ideal property follows by traciality and the operator norm
bound. The trace \(\lim_{\mathcal U}\tau_l\) on the quotient
is faithful. A convergent sequence from \(C_q^s\) gives
\eqref{eq:gamegram} there by taking the classes of the projections.

Conversely a projection in the quotient has projection lifts.
First take a self-adjoint lift \(A_l\). In each matrix algebra
replace \(A_l\) by its spectral projection for \([1/2,\infty)\).
The change in trace \(2\)-norm is at most \(2\|A_l^2-A_l\|_2\),
since \(\min\{|t|,|1-t|\}\le2|t(1-t)|\) for real \(t\).
Its ultralimit vanishes because the original class is idempotent.
For a whole projective measurement, lift its projections successively in
the complements of the previous lifts, compressing a self-adjoint
representative to that complement before rounding. Compression
leaves its class unchanged since the target projections are
orthogonal. The last lift is the remaining projection.
This works independently for every question.
The resulting finite tables approach the required entries
along \(\mathcal U\), giving ordinary closure since the list is finite.

If a projection \(E\) has nonzero trace, its lifts \(E_l\) have
traces bounded away from zero on a set in \(\mathcal U\).
Ignoring the other indices, the corner \(E\mathcal A E\) is the
tracial ultraproduct of \(E_l\mathcal A_l E_l\) with traces divided
by \(\tau_l(E_l)\). Indeed the two null ideals agree there and
every corner element has a compressed lift. For a finite weighted
sum use a common ultrafilter and the same positive weights in
each factor. A sequence in the sum is trace-null exactly when
each of its components is. The other
two classes admit these operations directly. All statements about
zeros now follow from the representations of the table itself.
\end{proof}

A game in this paper specifies \(n\) questions, \(m\) answers,
and a list \(\mathcal L\) of forbidden outcome pairs \((i,j)\).
Equal-question agreement is always required. A solution of type
\(t\in\{q,\qa,\qc\}\) is a family as in \eqref{eq:gamegram} in
the corresponding algebra satisfying
\[
                  F_iF_j=0\qquad ((i,j)\in\mathcal L).
\]
These equations are equivalent to zero probabilities, since
\(\tau(F_iF_j)=\tau((F_iF_j)^*F_iF_j)\).
Forbidden pairs may repeat or include \(i=j\).
If questions have different numbers of answers, pad unused
answers with a prohibition on pairing each with itself.
We assume \(n\ge1,\ m\ge2\). In particular a diagonal
prohibition can force an individual answer to be unused.
This convention allows more general loss lists than a rule
accepting every equal answer to equal questions.

\section{Encoding a game in one rational table}\label{sec:parity}

\begin{theorem}\label{thm:parity}
Given a game as above, one can construct a single rational binary
table \(p\) such that for \(t=q,\qa,\qc\),
\begin{equation}\label{eq:equiv}
 p\in C_t^s
 \quad\Longleftrightarrow\quad
 \text{the game has a solution of type }t .
\end{equation}
The table is symmetric, synchronous and nonsignalling, and its
question--answer matrix is positive semidefinite. It has
\[
 L=5nm+10+80|\mathcal L|
\]
questions. Its construction is polynomial in the size of the
explicit game, with a common denominator dividing
\(7200 A m^2\), where \(A=64(1+n(m+1))^2\).
\end{theorem}

A table fixes pairings of named outcomes. We name products of
signs in pairs, so the table fixes the fourth moment of the signs.
Products that involve an answer see at most three signs. The
fourth moment therefore specifies a sector of positive weight
without fixing the answer statistics inside it. The remaining
task is to impose the forbidden pairs on precisely that sector
using only binary questions.

\subsection{A classical distribution for the complement}

Put \(\alpha=1/A\). Let \(Q\) be the synchronous table of
independent uniform answers, one answer chosen once for each
question. Write \(\mu\) for the uniform law of the assignments
\(u\in[m]^n\).

\begin{lemma}\label{lem:classical}
For every symmetric synchronous nonsignalling probability table
\(P\) on these alphabets, there is a probability law on classical
assignments whose table \(P_-\) satisfies
\[
                  \alpha P+(1-\alpha)P_-=Q .
\]
\end{lemma}
\begin{proof}
Write \(q_{x,a}\) for the one-party marginals.
On assignments set
\begin{align*}
 h_P(u)={}&1+\sum_x (m q_{x,u_x}-1)\\
   &+\sum_{x<y}\big(m^2 P_{x u_x,y u_y}
             -m q_{x,u_x}-m q_{y,u_y}+1\big).
\end{align*}
The pair summand has mean zero when either of its two arguments
is averaged uniformly. Thus \(\E_\mu h_P=1\). Conditioning on
\(u_x=a\) gives \(m q_{x,a}\) and conditioning on \(u_x=a,u_y=b\)
for \(x\ne y\) gives \(m^2 P_{xa,yb}\).
Consequently the signed law \(h_P\mu\) has the required pairings
\(P\), including the diagonal by synchrony.
The bound
\[
 |h_P|\le1+n(m+1)+\binom n2(m+1)^2
            \le(1+n(m+1))^2
\]
shows that \((1-\alpha h_P)\mu/(1-\alpha)\) is a probability.
Its table is \(P_-\).
\end{proof}

\subsection{The rational data}

For the definition of \(p\), choose \(u\) under \(\mu\), independently
of four signs \(z_1,\ldots,z_4\) with law
\[
  \Pr(z=\sigma)=
  \begin{cases}
       \alpha/8,&\prod_{j=1}^4\sigma_j=1,\\
       (1-\alpha)/8,&\prod_{j=1}^4\sigma_j=-1 .
  \end{cases}
\]
We call the first parity marked. Conditional on either parity,
any three of the signs are independent and fair.
Write \(s_j=(1+z_j)/2\) and \(f_{x,a}=\one_{\{u_x=a\}}\).
The first \(5nm+10\) binary questions have yes indicators
\begin{equation}\label{eq:ordinary}
 f_i,\qquad s_j,\qquad c_{jk}=s_js_k\ (j<k),\qquad
 d_{ji}=s_jf_i .
\end{equation}
Use their actual pair probabilities. Call these the ordinary
questions.

For each occurrence of \((i,i')\) in \(\mathcal L\) and each
marked pattern \(\sigma\), use a separate group. Suppressing
the occurrence index, write \(g=(i,i',\sigma)\) and define
\begin{equation}\label{eq:W}
 w_g=1+\sum_{j=1}^4(1-\sigma_j z_j)-f_i-f_{i'} .
\end{equation}
There are ten new binary questions \(H_{g,1},\ldots,H_{g,10}\)
for this group. Their purpose is to make the right side of
\eqref{eq:W} a sum of ten projections. The formula defining the
table will be valid even when \(w_g\) takes a negative value.

Write \(p(U)\) for a yes marginal and \(p(U,V)\) for a joint
yes--yes probability. For ordinary \(B\) and distinct question
indices in the same group, set
\begin{align}
 p(H_{g,r})&=\E[w_g]/10,\qquad
 p(B,H_{g,r})=\E[B w_g]/10, \label{eq:H1}\\
 p(H_{g,r},H_{g,t})&=\E[w_g(w_g-1)]/90 \quad (r\ne t),\label{eq:H2}\\
 p(H_{g,r},H_{g',t})&=\E[w_g w_{g'}]/100 \quad (g\ne g').\label{eq:H3}
\end{align}
Complete the table by symmetry, \(p(U,U)=p(U)\), and the binary
marginals. For example \(p(1,0\mid U,V)=p(U)-p(U,V)\).
No value of \(P\) or test of game solvability enters these formulas.

\begin{lemma}\label{lem:valid}
The data define a probability table with the stated positivity
and denominator properties. In its Gram representation, with
constant vector \(1\), one has the linear identity
\begin{equation}\label{eq:Hsum}
                   \sum_{r=1}^{10} H_{g,r}=w_g .
\end{equation}
\end{lemma}
\begin{proof}
On the unmarked parity at least one sign differs from \(\sigma\),
so \(1\le w_g\le9\). On the marked parity \(-1\le w_g\le9\).
Every ordinary outcome, yes or no, has the same conditional mean
on the two parities. Thus its joint probability with a yes answer
from group \(g\) is at least \( (1-2\alpha)/10\) times its marginal.
Use \(10-w_g\ge1\) for a no answer. The same bounds with ordinary
outcome replaced by \(1\) apply to the marginals themselves.

For different groups the four probabilities are expectations of
products of \(w\) or \(10-w\), divided by \(100\).
Each product is at least one on the unmarked parity and at least
\(-11\) on the marked parity. Thus all are nonnegative.
For two distinct questions in one group the four numerators
before averaging and division by \(90\) are
\[
 w(w-1),\qquad w(10-w),\qquad w(10-w),\qquad(10-w)(9-w).
\]
The first and last are nonnegative since \(w\) is an integer at
most \(9\). The middle ones are at least \(9\) on the unmarked
parity and at least \(-11\) on the marked parity. The choice
\(\alpha\le1/64\) suffices throughout. This proves all probability
constraints.

For the Gram assertion, keep the ordinary indicators in their real
\(L^2\) space, and represent a new yes answer by \(w_g/10+e_{g,r}\).
For different groups place the vectors \(e_{g,r}\) in mutually
orthogonal spaces orthogonal also to this \(L^2\) space. Within
one group take their Gram matrix to be
\[
       \frac{\E[w_g(10-w_g)]}{90}
          \left(I_{10}-\frac{\one\one^{\mathsf T}}{10}\right),
\]
where \(\one\) is the column of ten ones. This is positive
semidefinite by the preceding calculation. Its row sums vanish,
giving \eqref{eq:Hsum}. Its diagonal contribution is
\(\E[w_g(10-w_g)]/100\), so each yes vector has squared norm
equal to its marginal. Its off-diagonal contribution is
\(-\E[w_g(10-w_g)]/900\), giving \eqref{eq:H2}.
All other pairings agree directly. Taking no vectors as \(1\)
minus yes vectors proves positivity of the full matrix.

For the denominator bound, condition on one of the sixteen sign
patterns, leaving integer coefficients and at most two answer
indicators per term. Their product has mean in
\(\{0,1/m,1/m^2\}\), with the constant term of mean one.
The pattern weights have denominator dividing \(8A\).
The additional denominators \(10,90,100\) divide
\(900\). This proves the common bound and gives a polynomial
calculation by expanding each entry separately.
\end{proof}

\subsection{Extracting a perfect strategy}

Suppose \(p\in C_t^s\) and represent its yes answers by projections
in a faithful tracial algebra of the indicated type. An affine Gram identity transfers to these projections. In
fact let \(T_0=I\), let \(T_i\) be the yes projections and write
\(G_{ij}=\tau(T_iT_j)\), known from the pairings and marginals.
If a real linear combination of the corresponding Gram vectors
vanishes, its operator counterpart \(X=\sum_i a_iT_i\) satisfies
\[
               \tau(X^*X)=a^{\mathsf T}Ga=0.
\]
Faithfulness gives \(X=0\).
Write \(F_i,S_j,C_{jk},D_{ji}\) for the ordinary projections.
For each \(x\), \(\sum_a F_{x,a}=I\) by \eqref{eq:ordinary}.

We first justify the products in \eqref{eq:ordinary}. For ordinary
indicators \(U,V\) with listed product \(J\), the table gives
\[
 \tau(JU)=\tau(JV)=\tau(J)=\tau(UV).
\]
The first equalities give \(J\le U,V\) since the projections
\(I-U,I-V\) are trace-orthogonal to \(J\).
Now \(U-J,V-J\) are projections with zero product trace, hence
orthogonal. Thus \(UV=VU=J\).
Consequently the \(Z_j=2S_j-I\) are commuting signs commuting
also with every original \(F_i\). Pairings between different
questions do not in general impose commutation of their answers.

For each pattern \(\sigma\) form the joint projection
\[
               E_\sigma=\prod_{j=1}^4\frac{I+\sigma_j Z_j}{2}.
\]
Its trace is known from the table. Indeed it is the pairing of
the first two factors with the last two, since each of these
two products is affine in the \(S_j,C_{jk}\). Each marked
\(E_\sigma\) therefore has trace \(\alpha/8>0\).
Fix one marked pattern for all forbidden pairs. For
\(g=(i,i',\sigma)\), compressing \eqref{eq:Hsum} gives
\[
 0\le E_\sigma\Big(\sum_{r=1}^{10}H_{g,r}\Big)E_\sigma
     =E_\sigma-E_\sigma F_i-E_\sigma F_{i'} .
\]
The last two terms being subtracted are projections \(P,Q\).
Compressing \(P+Q\le E_\sigma\) to \(P\) gives
\((QP)^*(QP)=0\), hence \(PQ=0\), including \(P=Q\).
The compressed question sums equal \(E_\sigma\).
Lemma~\ref{lem:corners} gives a solution of type \(t\) there.
The compressed \(H_{g,r}\) need only be positive. We use no
commutation of these group projections with \(E_\sigma\).

\subsection{Realizing the table from a perfect strategy}

Conversely take a solution of type \(t\), with table \(P\).
Use a classical direct sum over the sixteen sign patterns with
the prescribed weights. At marked patterns use the solution
projections. At unmarked patterns use the classical assignment
law of Lemma~\ref{lem:classical}. Thus the unconditional answer
pairings are \(Q\). Realize all ordinary products by actual
products with the scalar signs.

Each ordinary Gram entry agrees with the prescribed one.
Indeed, conditional on a parity the answer model is the same
at every sign pattern. A term involving an answer has at most
three signs, even in a product \(c_{jk}d_{\ell i}\). Its
sign factor has the same mean on both parities, so its answer
factor enters only through the mixture
\(\alpha P+(1-\alpha)P_-=Q\). Terms without answers already
have the correct sign law.
This argument also evaluates all affine combinations of the
ordinary vectors.

For each group let \(W_g\) be the operator in \eqref{eq:W}.
On the marked patterns \(F_i,F_{i'}\) are orthogonal, so
\(F_i+F_{i'}\) is a projection. On the other patterns both are
classical and a mismatch contributes at least two.
Thus \(W_g\) has integer spectrum in \(\{0,\ldots,9\}\).
For \(1\le l\le10\) form the spectral projections
\[
            J_{g,l}=\one_{[l,\infty)}(W_g).
\]
They sum to \(W_g\), and
\(\sum_{l\ne l'}J_{g,l}J_{g,l'}=W_g(W_g-I)\).
Take an independent uniform permutation \(\pi_g\) of ten symbols
for each group by another finite classical direct sum. Put
\(H_{g,r}=J_{g,\pi_g(r)}\).
Averaging over permutations gives exactly
\eqref{eq:H1} and \eqref{eq:H2}. Between groups independence
gives the ordered product \(W_g W_{g'}/100\) before tracing.
This gives \eqref{eq:H3} without any commutation assumption
between groups. All required averages are thus pairings of
affine combinations of ordinary vectors, already checked.
This proves Theorem~\ref{thm:parity}.
\hfill\(\square\)

\paragraph{Finite dimensions.}
Let \(d\) be the smallest matrix dimension of a game solution
and let \(D\) be the smallest faithful representation dimension
of a finite tracial realization of \(p\). Whenever they exist,
\[
               d\le D\le \big(1+L(L+1)/2\big)d .
\]
The lower bound follows by restricting to the marked corner.
A game solution may use just one simple summand, since the
projection equations hold on every summand. The construction
uses a convex combination of blocks of dimensions at most \(d\).
The \(L\) marginals and \(\binom L2\) distinct yes--yes entries
determine the whole table. Carath\'eodory's theorem therefore
retains at most \(1+L(L+1)/2\) blocks with new positive weights.
This estimate concerns existence and requires no algorithm for
finding the solution.

\section{Almost independent answers to distinct questions}
\label{sec:dilute}

The zeros in a synchronous table at equal questions are compulsory.
How much structure must be visible at \emph{different} questions?
We show that every one of their four answer probabilities can
be brought arbitrarily close to \(1/4\), preserving all three
membership problems. The recovery uses an operator identity that
is forced by the pair moments alone.

\begin{theorem}\label{thm:dilute}
Fix an integer \(k\ge2\) and put \(h=2^k,\ N=h^2\).
For any binary symmetric nonsignalling synchronous table \(p\)
on \(L\) questions there is a table \(\widehat p\) on
\((2N-1)L\) binary questions with the following properties.
\begin{enumerate}
\item The map is affine over the rationals. For distinct questions
each probability differs from \(1/4\) by at most \((2h+1)/(4h^2)\).
For each question each marginal differs from \(1/2\) by at most
\(1/(2h)\).
\item Membership of \(p\) and \(\widehat p\) is equivalent in
each of \(C_q^s,C_{qa}^s,C_{qc}^s\), and also for classical
shared randomness. The map preserves positivity of the moment
Gram matrix.
\item If a synchronous finite quantum table lies within
\(\eta\) of \(\widehat p\) in entrywise maximum norm, a synchronous
finite quantum table on the original questions lies within
\(4N(1+h)^3\sqrt{\eta}\) of \(p\). In fact the coefficient
can be taken to be \(5h\sqrt{N+2h(N-1)}+2h+N\).
Recovery uses the same tracial algebra as the approximating table.
\end{enumerate}
\end{theorem}

\begin{proof}
Write \(X_i=2F_i-I\) for the sign attached to question \(i\)
in a tracial representation, where \(F_i\) is its yes-projection.
Use \(m_i\) and \(c_{ij}\) for the prescribed first moments
and pair moments of the signs, available directly from \(p\)
whether or not there is a representation. For signs \(s,t=\pm1\)
the probabilities are
\[
              \frac{1+s m_i+t m_j+st c_{ij}}4 .
\]
In particular \(c_{ii}=1\).

\paragraph{Two orthonormal bases.}
Give \(\Omega=\{0,1\}^k\times\{0,1\}^k\) uniform probability.
Use the following real sign functions, with all exponents computed
modulo two. The indices \(u,v\) run over \(k\)-bit vectors.
\[
 \chi_{uv}(x,y)=(-1)^{u\cdot x+v\cdot y},\qquad
 b_{uv}(x,y)=(-1)^{x\cdot y+u\cdot x+v\cdot y+u\cdot v}.
\]
The characters form an orthonormal basis. Multiplying all by
the same sign function and changing individual signs yields
the second orthonormal basis \(b\). Every \(b_{uv}\) has mean
\(1/h\), since summing first over \(x\) leaves only \(y=u\).
The same calculation gives
\(\lvert\langle\chi_{uv},b_{rs}\rangle\rvert=1/h\)
for every pair. List the \(N-1\) nonconstant characters as \(a\)
and the \(N\) functions of the second basis as \(b\).
The constant function is excluded from the questions.

\paragraph{The forward map.}
For each \(i\) and each of these \(2N-1\) functions \(f\)
use the formal sign \(f(\omega_i)X_i\). The variables \(\omega_i\)
are independent uniform points of \(\Omega\), independent of
the original signs. Thus their prescribed moments are
\[
 \widehat m_{if}=\overline f\,m_i,\qquad
 \widehat c_{if,jg}=
 \begin{cases}
 \langle f,g\rangle & i=j,\\
 \overline f\,\overline g\,c_{ij} & i\ne j,
 \end{cases}
 \qquad \overline f=\mathbb E f .
\]
These formulas define the output on all promised inputs.
Within one group the two means and the pair moment at distinct
questions have total absolute value at most \(2/h\).
Across groups the sum is at most \(2/h+1/h^2\).

This proves the probability bounds and in particular positivity.
The forward construction preserves any of the indicated exact
models by adjoining a finite classical register. Only pairwise
independence is needed. For example, view \(\Omega\) as a field
of \(N\) elements by any bijection. Take \(d\) least with
\(N^d\ge L\) and choose \(L\) distinct points of its \(d\)-space.
A uniform affine functional on that space has pairwise independent
uniform values there and uses at most \(N^2 L\) register states.
Continuity gives the forward implication for \(C_{qa}^s\).
Positivity of the moment Gram matrix including the identity is
preserved by tensoring each original Gram vector with
\(f(\omega_i)\) in the classical register space, using the
constant function for the identity.

\paragraph{An exact inverse.}
Suppose a tracial model with faithful state \(\tau\) gives
\(\widehat p\). Call its observed self-adjoint unitaries
\(A_{ia},B_{ib}\). Define
\[
   X'_i=h^{-1}\sum_b B_{ib},\qquad
   A'_{ia}=\sum_b \langle a,b\rangle B_{ib}.
\]
The change of basis from \(b\) to the constant and the characters
\(a\) is orthogonal. Therefore as an operator identity
\begin{equation}\label{eq:square}
        (X'_i)^2+\sum_a(A'_{ia})^2=\sum_b B_{ib}^2=N I .
\end{equation}
Indeed the coefficient of each ordered product \(B_{ib}B_{ic}\)
on the left is
\[
   h^{-2}+\sum_a\langle a,b\rangle\langle a,c\rangle=\delta_{bc}.
\]
The first term comes from the constant character.
No two of the \(B_{ib}\) need commute. The specified Gram
matrix also gives
\(\tau((A_{ia}-A'_{ia})^2)=0\), so \(A_{ia}=A'_{ia}\).
Subtracting \(N-1\) copies of \(I\) in~\eqref{eq:square}
proves \((X'_i)^2=I\). The formulas for the means and cross
moments give \(\tau(X'_i)=m_i\) and
\(\tau(X'_i X'_j)=c_{ij}\) for \(i\ne j\).
The projections \((I+X'_i)/2\) thus recover \(p\).
This also gives a classical inverse when the starting algebra
is commutative.

\paragraph{A stable inverse.}
Now let each observed probability differ from its target by
at most \(0<\eta\le1\), and use the same definitions.
Sign means and pair moments differ by at most \(4\eta\).
Use the norms \(\|T\|_r=\tau(|T|^r)^{1/r}\).
Fix \(i\) and suppress it temporarily. Sum the squared defects
before estimating them. By~\eqref{eq:square},
\[
 \sum_a\|A_a-A'_a\|_2^2
 = 2N-1-\|X'\|_2^2
       -2\sum_{a,b}\langle a,b\rangle\,\tau(A_aB_b).
\]
The target value is zero. In the expansion of \(\|X'\|_2^2\)
the coefficients sum to \(N^2/h^2=N\), and each row of
\((\langle a,b\rangle)\) has absolute sum \(N/h=h\).
The squared defects therefore sum to at most
\(4\eta[N+2h(N-1)]\). Also
\(\sum_a(\|A_a\|_2+\|A'_a\|_2)^2\le4N\) by~\eqref{eq:square}.
Apply tracial Cauchy--Schwarz to
\(A_a(A_a-A'_a)+(A_a-A'_a)A'_a\), then Cauchy--Schwarz
over \(a\). Restoring \(i\) gives
\[
 \|(X'_i)^2-I\|_1\le\sum_a\|A_{ia}^2-(A'_{ia})^2\|_1
 \le D,\qquad D=4h\sqrt{N+2h(N-1)}\,\sqrt\eta .
\]
Let \(Y_i\) be the spectral sign of \(X'_i\), using \(+1\) at
zero. Put \(E_i=Y_i-X'_i\). Both \(\big||x|-1\big|\)
and its square are bounded by \(|x^2-1|\), so
\(\|E_i\|_1,\|E_i\|_2^2\le D\).
In \(Y_iY_j-X'_iX'_j=E_iY_j+Y_iE_j-E_iE_j\) each term
has trace of absolute value at most \(D\), using
Cauchy--Schwarz for the last one. Since the coefficient
sum of \(X'_i\) is \(h\), we obtain
\[
 |\tau(Y_i)-m_i|\le D+4h\eta,\qquad
 |\tau(Y_iY_j)-c_{ij}|\le 3D+4N\eta\quad(i\ne j).
\]
The diagonal sign moments are one. Substitution into the
probability formula gives error at most \(5D/4+(2h+N)\eta\).
This gives the sharper coefficient, which for \(h\ge4\) is
at most \(10h^{5/2}\le4N(1+h)^3\). Both bounds are trivial
for \(\eta>1\). The synchronous approximation theorem
of Kim, Paulsen and Schafhauser allows exactly synchronous finite
approximants for a synchronous member of the quantum closure.
Letting \(\eta\) tend to zero therefore gives the remaining
converse.
\end{proof}

The forward bound around \(1/4\) concerns distinct questions.
The inverse estimate controls all entries with a constant
independent of the number of original questions.
Increasing \(k\) makes the entire table arbitrarily close, entry
by entry, to the classical synchronous law obtained by preassigning
independent fair coins to the questions. The correlations in the
enlarged list still obey exact linear dependencies.
\section{Complexity and promises}\label{sec:complexity}

\paragraph{The three source problems.}
Let \(\mathcal W_t\) be the set of explicit games solvable in
class \(t\) as in Section~\ref{sec:models}. For each decision,
we first reduce a complete predicate to one game. We then
arrange the promise for that decision and compile the resulting
game to one table. The three reductions can have different
images. The promises need only hold on their respective images.

\paragraph{Finite attainment.}
For the \(\Sigma^0_1\) lower bound start with halting on empty
input, hardwiring any input data. Ji, Natarajan, Vidick, Wright
and Yuen \cite[Theorem 12.6]{jnvwy} give a finite game.
On halting there is a finite-dimensional PCC strategy that
wins with certainty. On nonhalting even the unrestricted finite
tensor supremum is at most \(1/2\). Expand the bounded sampler
and decision procedure over all random choices. For a bounded
decider at a fixed index, increase a time bound until every
computation halts within it, testing all tape prefixes visible
in that time, including earlier end markers. Retain every
losing event of positive test weight. Use disjoint copies of
the players' question lists as a common alphabet, testing
these events across the copies and requiring equality on
identical questions. The expansion is computable and can be
large.

PCC means projective, consistent and commuting on supported
question pairs \cite[Definitions 5.8--5.11]{jnvwy}. For each
projector \(T\) on \emph{either} list, consistency gives
\((T\otimes I)\psi=(I\otimes T)\psi\) on a common
\(\mathcal H\otimes\mathcal H\). On the algebra generated by
both lists, \(\tau(D)=\langle\psi,(D\otimes I)\psi\rangle\)
is tracial because
\[
 \tau(TD)=\langle\psi,(D\otimes T)\psi\rangle=\tau(DT)
\]
and one may cycle generators successively. The tested
probabilities are \(\tau(F_iF_j)\). Quotienting by the trace
null ideal gives a finite solution on halting. Conversely, a
finite solution restricts on the two lists to a finite tensor
strategy by \cite[Corollary 5.6]{psstw}. Even a closure solution
would give finite strategies on the original game with loss
tending to zero, contradicting the nonhalting bound.

\paragraph{Two reductions by a zero agreement.}
For the other two rows use the uniform constructions in the
proofs of \cite[Theorems 6 and 8]{forcedpaper}. We first
add a short list of forbidden pairs to the games they produce. We recall the exact hypotheses, including
the existence assertions, since a claim about every perfect
strategy would be insufficient if there were none.

For a game with designated distinct questions \(x,y\) write
\(Z(G)\) for the game obtained by adding the prohibitions
\[
       ((x,a),(y,a)) \quad\text{and their reversals, for every answer }a .
\]
Thus a solution of \(Z(G)\) is exactly a solution of \(G\)
with agreement zero at that pair, by nonnegativity.
The reversed entries coincide by traciality. For
\(\qa\) the extra zeros hold in the limiting table. No exact
finite approximation of those zeros is needed.

\emph{Closure.}
Given an ordinary program producing a convergent rational
sequence \(d_s\) in \([0,1]\), the construction of
\cite[Theorem 6]{forcedpaper} computes a finite synchronous
game \(F(d)\) with at most three answers. It has no finite
perfect strategy. Perfect closure correlations exist and
all have agreement \(\lim_s d_s\) at the specified pair.
In the commuting model every agreement in \([0,1]\) occurs
at perfection. The game is computed from the program, without
a modulus or an oracle for the limit.

Fix a total computable predicate \(R_0(e,h,j)\) for a
\(\Pi^0_2\)-complete set. On input \(e\) put \(R(h,j)=R_0(e,h,j)\).
The test is \(\forall h\ge1\,\exists j\ge1\ R(h,j)\).
At stage \(s\ge1\) set
\[
 m_s=\min\big(\{h\in\{1,\ldots,s\}:\ \neg R(h,j)
                        \text{ for all }1\le j\le s\}\cup\{s+1\}\big),
 \qquad d_s=2^{-m_s}.
\]
If the sentence is true, the witnesses to any fixed finite
prefix eventually all appear, so \(m_s\to\infty\).
Otherwise \(m_s\) stabilizes at the least index with no witness.
Thus \(d_s\) always converges, with limit zero exactly in the
first case. Consequently \(Z(F(d))\) has solvability indicators
\((0,\mathbf{1}_{\{\forall h\,\exists j\ R(h,j)\}},1)\)
in the order \(q,\qa,\qc\). In particular the constant sequence
\(d_s=1\), used separately, gives a fixed game \(V=Z(F(1))\)
with indicators \((0,0,1)\).

\emph{Commuting.}
Given a program returning rationals \(q_n\) within \(2^{-n}\)
of \(z\in[0,1]\), the construction of
\cite[Theorem 8]{forcedpaper} computes a finite synchronous
game \(B(z)\) with a perfect commuting strategy and forced
agreement \(z\) in that model. For a machine \(e\) set
\[
 z_e=
 \begin{cases}
 2^{-(t+1)} & \text{if the first halt occurs at step }t\ge0,\\
 0 & \text{if the machine never halts}.
 \end{cases}
\]
Simulate through step \(n\) and return the indicated value if
the halt has occurred, and zero otherwise. The error is at most
\(2^{-n}\), uniformly in \(e,n\). Thus \(Z(B(z_e))\) has a
commuting solution precisely for nonhalting. We enforce the
other two promises below.

\paragraph{Dependence of these reductions.}
The first version used a recursive verifier and the explicit
compression construction of Mousavi, Nezhadi and Yuen
\cite[Sections 4--6]{mny}. We replace that step here.
In the printed \(I,I_W\) row of \cite[Table 4, p.~52]{mny},
a reported trivial pair passes regardless of the coordinate
reported for \(I_W\). This leaves a consistency inference in
the proof of \cite[Lemma 4.5, p.~59]{mny} unjustified for
that rule. The tagged games of the first version contain trivial
pairs.

To see the issue, take an even question length \(\ell\ge 2\)
and keep the honest sampling strategy of
\cite[Section 3.3]{mny}. On \(I\) report one fixed trivial
pair \((u,v)\) with zero answers. On \(I_W\) report the sample
from \(S_W\) with a zero answer. For the composite questions
also measure \(S_{\bar W}\) or \(E_{\bar W}\) on the opposite
register. These joint measurements exist because the registers
are separate. All comparisons outside the sampler then pass
by equality, by consistency with a marginal, or by the trivial
branch just described. Yet on \(I,I_A\) the sample agrees
with \(u\) only with probability \(2^{-\ell}\) for \(\ell\)-bit
questions. Our proof needs no claim about a corrected procedure.

The two constructions we use are given in full in the first
version of~\cite{forcedpaper}. Its Section 3 obtains a commuting
but non-closure game by diagonalizing the finite-witness
halting reduction against commuting moment tests. Its
Theorem 6 uses that game, the reader and the rotation construction.
The commuting direction of its Theorem 8 uses successively
narrower computable intervals. Neither argument uses the
membership classifications of this paper. The reductions here
are computable. Polynomial time for our subsequent encoding
is measured from the explicit game list.

\paragraph{Upper bounds.}
At fixed total finite matrix dimension one may enumerate all block
sizes. Use a convex combination of the normalized block traces.
The projection and partition equations, trace weights and
specified pairings impose polynomial constraints on real and
imaginary parts.
Real quantifier elimination decides feasibility. Enumerating the
dimension gives the \(\Sigma^0_1\) upper bound for \(q\).
By \cite[Theorem 3.6]{kps}, for \(\qa\) one asks for every
integer \(r\ge1\) whether some dimension realizes a synchronous
finite table within \(1/r\). This gives the \(\Pi^0_2\) bound.

For \(\qc\), test moment functionals on words of length at
most \(2r\) in the projection generators. Require the value one
on the identity, adjoint symmetry, traciality, modulus at most
one for every word, the prescribed pairings, and all projection
and partition relations multiplied on either side by words
whenever the degrees fit. Require the matrix of moments of
\(u^*v\) for words \(u,v\) of length at most \(r\) to be
positive semidefinite. Every such test is decidable by real
quantifier elimination. If all succeed, a diagonal subsequence
gives a positive tracial functional on all words satisfying the
relations. Indeed, each fixed constraint holds at all sufficiently
high levels and is closed in the finitely many moments it uses.
In the Hilbert space obtained by quotienting the
null vectors and completing, each generator acts by left
multiplication as a bounded projection. Indeed for a generator
\(F\) and polynomial \(a\),
\[
 \|Fa\|_2^2+\|(I-F)a\|_2^2=\|a\|_2^2 .
\]
The two-sided tests ensure that every matrix coefficient of
each defining relation between polynomial vectors is zero.
The vector of the identity induces the required trace on the
generated \(C^*\)-algebra. This proves the \(\Pi^0_1\) upper
bound and compactness by the same diagonal argument.
For the game problems, impose the specified zeros instead of
all entries. In the closure test the selected entries must
be smaller than \(1/r\) at level \(r\). Compactness of the
space of tables then gives a single limit satisfying all zeros.

\paragraph{Unrestricted alphabets.}\label{par:general}
The conjecture of \cite[pp.~6--7]{fms} also covers
nonsynchronous, rectangular inputs. We use the conventions
of \cite[Definitions 3.1--3.2]{fms}.
For each integer \(r\ge1\) ask whether there exist local finite
dimensions and a tensor strategy whose table is within
\(1/r\) of the input in maximum norm. At given dimensions,
the constraints on a unit vector and local projective
measurements, together with the entry inequalities, are real
polynomial conditions. This gives \(\Pi^0_2\) and, with equality and just
the dimension search, \(\Sigma^0_1\) for finite membership.
For commuting membership use separate projective generators
for the players with cross commutation, omit traciality and
keep the moment argument above. This gives \(\Pi^0_1\).
All tests allow real algebraic input coefficients.

For any larger question alphabets on the two sides, duplicate
old questions independently. Give spare answers probability
zero. These operations preserve realizations and commute with
limits. Restricting to the old questions and merging spare
answers into one old answer recovers the original table in
each model. Thus the fixed-size lower bounds of Theorem~\ref{thm:fixed}
pass to these alphabets for membership, since the original
binary table is synchronous.
The padding need not preserve the near-uniformity condition.

\paragraph{Separating the promises.}
One further fixed game \(U\) with indicators \((0,1,1)\)
is supplied by the synchronous linear system separation of
Kim, Paulsen and Schafhauser
\cite[Corollary 4.4 and Theorem 4.5]{kps}.
Alternatively use \(Z(F(0))\) for the constant zero sequence.

Two operations realize Boolean conjunction and disjunction of
solvability in each of the three classes.
For \(G\wedge H\), use the disjoint union of questions and
constraints. Restriction proves necessity. Tensoring solutions
proves sufficiency, using tensor products of finite approximants
for \(\qa\). For \(\qc\) one may tensor the two tracial vector
representations and take the induced product trace.
Use the disjunction game of Man{\v c}inska and Schmidt
\cite[Section 4 and Lemma 4.3]{disjunction}. We give the
tracial argument to cover all three classes.
For \(G\vee H\), use pairs \((x,y)\) of questions, one from
each game. An answer chooses a game by a tag and answers its
question. Forbid every pair of different tags, and for answers
with the same tag enforce that game's prohibitions. A solution
of either game suffices. Conversely, the projection obtained
by summing the outcomes of one tag is the same at every
question. Each such sum is orthogonal to the complementary
tag sum at every other question, giving both projection
inequalities. These common tag projections commute with all
the outcomes. Compress to a nonzero tag and fix the unused
question, invoking Lemma~\ref{lem:corners} to obtain a solution
of the selected game.

Let \(G_e\) be the doubled halting game above, \(P\) the
input universal--existential sentence and \(d\) its sequence.
Abbreviate the halting predicate by \(\operatorname{Halt}(e)\).
The three many-one reductions are now
\[
\begin{array}{lll}
\toprule
\text{source}&\text{output game }H&
                   \text{indicators in order }q,\qa,\qc\\
\midrule
\text{halting} &G_e\vee U&(\one_{\{\operatorname{Halt}(e)\}},1,1)\\
P & Z(F(d)) &(0,\one_{\{P\}},1)\\
\text{nonhalting}& Z(B(z_e))\wedge V &(0,0,\one_{\{\neg\operatorname{Halt}(e)\}})\\
\bottomrule
\end{array}
\]
For each input apply
Theorem~\ref{thm:parity} once to the indicated \(H\).
The output table has exactly the displayed memberships,
including the constant coordinates on both yes and no inputs.
No membership oracle is used.
Theorem~\ref{thm:dilute} preserves all
three memberships and adds the asserted probability bounds
by choosing \(h\) sufficiently large. Its fixed rational
coefficients increase the common denominator by at most a
constant factor for fixed \(h\). Together with
\(C_{\qs}^s=C_q^s\) this proves Theorem~\ref{thm:membership}.
\hfill\(\square\)

\begin{corollary}
No computable function of the number of questions bounds the
matrix dimension required by all finite quantum yes instances
in this reduction, even under the first promise in
Theorem~\ref{thm:membership}.
\end{corollary}
\begin{proof}
Such a bound followed by the fixed-dimension feasibility test
would decide the promised problem.
\end{proof}

\section{A fixed number of binary questions}\label{sec:fixed}

We now hold the number of questions constant. The game is
encoded in the digits of one rational number. We first compile
its constraints into a fixed list of operator equations, then
into affine equations on projections. Finally we modify the
probability table of Section~\ref{sec:parity}. The last step
must keep the number of questions independent of the denominators.

\begin{theorem}\label{thm:fixed}
For every fixed \(\delta>0\) there are an integer \(L_0\) and
three rational arrays \(M_0,M_1,M_2\) on \(L_0\) binary questions
such that
\[
                    p_\theta=M_0+\theta M_1+\theta^2M_2
                    \qquad(0\le\theta\le1)
\]
is symmetric, synchronous and nonsignalling, has fixed one-party
marginals independent of the parameter, has positive
semidefinite question--answer matrix, and satisfies
\[
        |p_\theta(a,b\mid x,y)-1/4|<\delta\qquad (x\ne y).
\]
Given \(\theta\in[0,1]\cap\mathbb Q\), each membership problem
on this one curve has the completeness class in
Theorem~\ref{thm:membership}, with the same additional promises
for hardness. This is also true given just the rational table.
The reduction from an explicit game takes polynomial time in
its explicit description, including the alphabet sizes.
There is no uniform bound on the denominators at fixed \(L_0\).
\end{theorem}

We work in the three classes of tracial algebras of
Section~\ref{sec:models}. Besides finite direct sums and nonzero
corners, each permits tensoring with a full matrix algebra with
its normalized trace. For the ultraproduct class this follows
entry by entry for a fixed matrix size, because the squared
tracial \(2\)-norm of a matrix is the sum of the squared
\(2\)-norms of its entries divided by the matrix size.

\subsection{Reading a game on a nonzero corner}

\begin{lemma}\label{lem:clock}
There is a fixed finite system of noncommutative polynomial
equations on projections, unitaries and positive contractions.
Its coefficients are affine over the rationals in \(\theta\).
From any game of Section~\ref{sec:models} one can produce a
rational parameter for which solvability of this system in
each class is equivalent to solvability of the game in
the same class.
\end{lemma}

\begin{proof}
Number the question--answer pairs \(0,\dots,L-1\), with
\(L=nm\). We seek projections \(F_i\) with each prescribed
question sum equal to the identity and each forbidden sum
\(F_i+F_j\) at most the identity. For projections this last
condition is equivalent to orthogonality, by compression to
the first projection. This includes \(i=j\).

\paragraph{A finite instruction string.}
An address and an accumulator both start at zero.
Use the following fixed set of digits.
\[
\begin{array}{cl}
 \toprule
 0 & \text{do nothing}\\
 1 & \text{increase the address by one}\\
 2 & \text{decrease the address by one}\\
 3 & \text{add the addressed projection to the accumulator}\\
 4 & \text{require the accumulator to be the identity, then clear it}\\
 5 & \text{clear the accumulator}\\
 6 & \text{end and restart}\\
 \bottomrule
\end{array}
\]
An addition of index \(i\) is the string \(1^i\,3\,2^i\).
For each question add its outcomes, then write \(4\).
For each forbidden pair add its two entries, then write \(5\).
End with a single \(6\). Every address lies in
\(\{0,\dots,L-1\}\). Requiring all partial sums to be positive
contractions imposes orthogonality within every group of
additions. The identity tests impose completeness.
Before padding the length is
\[
 M_* = L^2+n+1+
           \sum_{(i,j)\in\mathcal L}(2i+2j+3).
\]
Indeed the question tests visit every index once, at total
addressing and addition cost \(\sum_{i<L}(2i+1)=L^2\).
Each occurrence of a prohibition contributes separately.

Pad on the left with zeros. If the resulting digits are
\(d_0,\dots,d_{M-1}\), take
\[
               \theta=\sum_{t=0}^{M-1} d_t 16^{-t-1}.
\]
Stop padding as soon as \(0<\theta<1/\max\{M,L\}\).
Every suffix code lies in \([0,6/15]\). After \(j\) extra
zeros, \(\theta\max\{M,L\}\le(6/15)(M_*+L+j)16^{-j}\),
so \(O(\log(M_*+L))\) extra digits suffice. The denominator
divides \(16^M\), giving polynomial bit cost.

\paragraph{The fixed equations.}
Use unitaries \(U,V\), projections \(R,E,S\), and positive
contractions \(D,B,H,K,C,Z,A\). We use \(U\) for time,
\(V\) for changing addresses, \(R\) to start the string and
\(E\) to select the part of the address space on which the game
will be read. Impose
\begin{align}
 UV&=VU,\quad UE=EU,\quad VR=RV,\quad RE=ER,
      \quad SR=RS,\quad SE=ES, \label{eq:clockcomm}\\
 U^*DU&=D+\theta I-H,\quad H=RHR,\quad
 V^*BV=B+\theta I-K,\quad K=EKE .\label{eq:clockmass}
\end{align}
Use seven projections \(P_0,\ldots,P_6\) with sum \(I\), each
commuting with \(C\). Put \(J=\sum_{d=0}^6dP_d\). Require
\begin{equation}\label{eq:cursor}
     CR=\theta R,\quad 16 C-J=Z/2,\quad
     U^*CU=Z/2+\theta P_6,\quad AR=0 .
\end{equation}
For all seven digits impose the following equations
using multiplication on the right by \(P_d\).
\begin{align}
       U^* S U P_d &=
       \begin{cases}
          VSV^*P_d & d=1,\\
          V^*SVP_d & d=2,\\
          SP_d &\text{otherwise},
       \end{cases} \label{eq:address}\\
       U^* A U P_d &=
       \begin{cases}
          (A+ES)P_d & d=3,\\
          0 & d=4,5,6,\\
          AP_d &\text{otherwise},
       \end{cases}
       \qquad AP_4=EP_4 . \label{eq:acc}
\end{align}
No commutation of successive values of the addressed projection
is assumed.

\paragraph{Common-corner claim.}
Let \(X_t=U^{-t}XU^t\) and let \(i_t\) be the address just before
instruction \(d_t\). We claim that one projection \(Q=ER\) satisfies
\[
 \tau(Q)\ge\theta^2,\qquad [S_t,Q]=0,\qquad
 Q S_t Q=Q V^{i_t} S V^{-i_t} Q\qquad (0\le t<M).
\]
In particular every visit to an address reads the same projection
in the same corner.

Taking the trace in the second clock difference of
\eqref{eq:clockmass} gives \(\tau(E)\ge\tau(K)=\theta\).
Compressing the first to \(E\) and taking the trace cancels
the two terms involving \(D\), since \(UE=EU\). As
\(0\le H\le R\) and \(RE=ER\),
\[
 \tau(Q)=\tau(ERE)\ge\tau(EHE)=\theta\tau(E)\ge\theta^2>0 .
\]
This bound is for the given code. It needs no commutation
of \(H\) with \(E\).

Write \(c_t\) for the base-sixteen suffix starting at \(d_t\).
Inductively \(C_tR=c_tR\), starting with~\eqref{eq:cursor}.
The equation \(16C_t-J_t=Z_t/2\) bounds \(16C_t\) between
\(J_t\) and \(J_t+I/2\). On the range of \((P_d)_t\),
which reduces \(C_t\), the spectrum of \(16C_t\) thus lies
in \([d,d+1/2]\). These intervals are disjoint and
\(16c_t-d_t\in[0,6/15]\). The range of \(R\) lies in the
\(c_t\)-eigenspace of \(C_t\), so \((P_{d_t})_tR=R\).
The cursor update gives the next suffix on \(R\), with a restart
after the last digit.

Put \(\eta_t=1,-1,0\) for digits \(1,2\) and all others,
respectively. Right multiplication of the translated
\eqref{eq:address} by \(R\) removes the active digit projection.
Since \(V\) commutes with \(U,R\), we get
\[
 S_{t+1}R=V^{\eta_t}(S_tR)V^{-\eta_t},
 \qquad S_tR=V^{i_t}SV^{-i_t}R
\]
by induction from \(i_0=0\). The latter right side has range
in \(R\) by \(SR=RS\) and \(VR=RV\). Self-adjointness gives
\([S_t,R]=0\), and \(U,S\) both commute with \(E\). This
proves the claim without moving \(V\) past \(E\).

\paragraph{Extracting a solution.}
Every address is read. Denote the resulting projection by
\(F_i=QS_tQ\) at any visit to \(i\). Put \(A'_t=QA_tQ\).
We have \(A'_0=0\) by~\eqref{eq:cursor}. Removing the active
digit projection and compressing~\eqref{eq:acc} to \(Q\) gives
\[
 A'_{t+1}=
 \begin{cases}
 A'_t+F_{i_t} & d_t=3,\\
 0 & d_t=4,5,6,\\
 A'_t & \text{otherwise},
 \end{cases}
 \qquad A'_t=Q\ \text{if }d_t=4.
\]
Here \(QES_tQ=QS_tQ\). The inequalities \(0\le A'_t\le Q\)
survive compression even if \(A_t\) does not commute with \(Q\).
Just before a digit \(5\) they give \(F_i+F_j\le Q\), and
the test before a digit \(4\) gives the question sum \(Q\).
These are the game constraints in the corner with trace
\(\tau(\,\cdot\,)/\tau(Q)\), in the original class by
Lemma~\ref{lem:corners}.

\paragraph{Building a solution of the equations.}
Conversely take game projections \(F_i\) and adjoin matrix
registers of dimensions \(M,L\). Let \(U,V\) shift their
respective indices forward by one cyclically. Let \(R,E\)
select index zero in the respective registers. On the first
register use diagonal entries \(D[t]=((t-1)\bmod M)\theta\)
and \(H=M\theta R\). On the second use
\(B[j]=((j-1)\bmod L)\theta\) and \(K=L\theta E\).
These satisfy~\eqref{eq:clockmass} and are positive contractions
by padding. Take the time-diagonal cursor and digit projections
from the suffixes and the string, with \(Z[t]=2(16c_t-d_t)\).
The cursor equations hold, including at the last digit.

On the address register let \(S^{(0)}\) be block diagonal with
block \(F_{(-j)\bmod L}\) at \(j\). At time \(t\) with address
\(i\) take \(S\) to have block \(V^i S^{(0)}V^{-i}\).
Its block at address-register index zero is \(F_i\).
The accumulator \(A\) is the actual partial sum on that index
and zero on the others. The factor \(E\) in~\eqref{eq:acc}
is essential here. Updating at every index \(j\) would also
test the shifted list \(F_{(i-j)\bmod L}\), for which the game
constraints need not hold. Each partial sum at index zero is a positive
contraction by the game constraints. At the final digit the
address and accumulator are zero, giving the required cyclic
update. All equations now hold.
\end{proof}

\subsection{Affine equations on projections}

We use the graph projections and multiplication triangles of
Douglas and Mghirbi \cite[Section 4.2.1, equations (15)--(17)]{dm}.
Our version switches the legs in the \(3,4,5\) identity and
deduces support without additional complement variables.
Chen and Zhao \cite[Theorem 4.2]{cz} start from a real unitary
presentation admitting a tracial state and construct a binary
correlation independent of that state. Their relation columns
use \(\Lambda_j=1+\sum_w\lambda_{j,w}^2\), which enters
pairings in the denominator \cite[Lemma 4.9]{cz}. For varying
coefficients this normalization need not preserve polynomial
dependence. Here we need probability data even when no tracial
solution exists. We first keep all rows rational affine by a
constant rescaling, then prescribe the pairings by compensation.

\begin{lemma}\label{lem:affine}
The system in Lemma~\ref{lem:clock} can be replaced, preserving
solvability separately in each of the three classes, by a fixed
finite list of affine equations on projections \(F_1,\ldots,F_s\)
of the form
\[
       B_g(F)=b_{g0}(\theta) I+\sum_{i=1}^s b_{gi}(\theta) F_i=0
\]
with rational affine coefficients. We can require
\(\sum_{i=0}^s |b_{gi}(\theta)|\le1\) throughout \([0,1]\).
\end{lemma}
\begin{proof}
First replace each projection by \((I+u)/2\) for a self-adjoint
unitary \(u\), and each positive contraction by
\((2I+u+u^*)/4\) for a unitary \(u\).
For the converse to the latter substitution, if \(X=2A-I\)
for a positive contraction \(A\), use
\(u=X+i(I-X^2)^{1/2}\). This is in the same algebra by
continuous functional calculus. Treat a unitary and its adjoint
as two unitary letters and impose that their product is the
identity. A self-adjoint letter has square one.
Expanding gives real linear combinations of unitary words,
with coefficients affine in \(\theta\). Use finitely many
symbols for the empty word \(1\), the letters and all required
products, recording multiplication constraints \(uv=w\).
This list is fixed.

\paragraph{A unitary as an off-diagonal block.}
Use three projections \(e_1,e_2,e_3\) summing to \(I\).
For every symbol \(u\) and \(i<j\) we construct a self-adjoint
variable \(T_{ij}(u)\), specified by affine combinations of
projections. Write \(E=e_i+e_j,\ D=e_i-e_j\). Introduce
projections \(P,W\) for this pair and symbol, requiring
\[
 T=T_{ij}(u)=2P-E,\qquad
                   (3T+4D)/5=2W-E .
\]
Both projections are supported on \(E\).
Indeed on a vector \(x\) in the complement in a faithful
representation we have \(Wx=(3/5)Px\). Taking the inner
product with \(x\) gives \(\|Wx\|^2=(3/5)\|Px\|^2\),
whereas taking squared norms gives the factor \(9/25\).
Thus both vanish on the complement and \(T^2=E\).
Squaring gives \(TD+DT=0\), hence the two diagonal blocks
of \(T\) are zero. Consequently \(T=X_{ij}(u)+X_{ij}(u)^*\)
where \(X_{ij}(u)=e_iTe_j\) satisfies
\[
        X_{ij}(u)X_{ij}(u)^*=e_i,\qquad
        X_{ij}(u)^*X_{ij}(u)=e_j .
\]
Conversely any such off-diagonal block yields the required
projections, since \(T\) and \((3T+4D)/5\) square to \(E\)
in that corner. In particular the three \(e_i\) are equivalent,
so none is zero.

\paragraph{Multiplication from one more projection.}
For three symbols \(u,v,w\), require
\begin{equation}\label{eq:triangle}
     \tfrac13\big(I+T_{12}(u)+T_{23}(v)+T_{13}(w)\big)
                       \quad\text{to be a projection}.
\end{equation}
This is an affine equality to a fresh projection variable.
Its \((1,3)\) block on squaring gives
\[
                       X_{12}(u)X_{23}(v)=X_{13}(w).
\]
Conversely this identity gives all the other blocks of
idempotence by the two partial isometry identities. First impose
\eqref{eq:triangle} for \((1,1,1)\). Put
\(J_1=e_1,\ J_2=X_{12}(1)^*,\ J_3=X_{13}(1)^*\).
Then \(J_i^*J_i=e_1,\ J_iJ_i^*=e_i\). Setting
\(\rho_{ij}(u)=J_i^*X_{ij}(u)J_j\) gives unitaries in the
first corner. The reference triangle gives
\(\rho_{ij}(1)=e_1\) for every pair. Inserting
\(J_2J_2^*=e_2\) into the product identity gives
\[
                  \rho_{12}(u)\rho_{23}(v)=\rho_{13}(w).
\]
Thus the triangles \((u,1,u),(1,u,u)\) identify all three
placements of \(u\). Denote their common value by \(U_u\).

\paragraph{An ordered word.}
Take the letters \(a,s,p\) for the time unitary and the signs
of \(S,P_1\), respectively. Expanding \(U^*SUP_1\) in
\eqref{eq:address} gives the word \(a^*sap\) with coefficient
\(1/4\). For each prefix of length at least two, append
its last letter to the preceding prefix by a triangle. The inverse triangle gives \(U_{a^*}=U_a^*\), so
the last triangle reads
\[
 J_1^*X_{13}(a^*sap)J_3
   =J_1^*X_{12}(a^*sa)J_2\,J_2^*X_{23}(p)J_3
   =U_a^*U_sU_aU_p .
\]
The two preceding triangles read \(a^*s\) and \(a^*sa\) in
that order. This same induction recovers every word without
permuting factors.

Finally impose each expanded real linear equation on the
\(T_{12}(u)\), using \(T_{12}(1)\) for the constant.
Taking its \((1,2)\) block and identifying the two corners
gives exactly that equation on the \(U_u\). The converse holds
because the coefficients are real. The first corner with
normalized trace thus supplies a solution of the original system.
Conversely a solution supplies all the blocks in its three-by-three
matrix amplification, by using \(U_u\) in block \((i,j)\)
and the adjoint in \((j,i)\). This proves both implications.

\paragraph{Uniform normalization.}
Collect coefficients in each affine row, including the constant
as index zero. For the raw row \(a_i+\theta c_i\) use
\[
   N=\sum_i\bigl(|a_i|+|a_i+c_i|\bigr),\qquad
   b_i(\theta)=(a_i+\theta c_i)/N .
\]
Discard only rows with \(N=0\), which vanish identically.
Otherwise \(N\) is a fixed positive rational. Convexity gives
\(\sum_i|b_i(\theta)|\le1\) throughout the interval. A row
vanishing at just one parameter retains its place in the list.
\end{proof}

\subsection{Rational scalars as sums of a fixed number of projections}

The integer spectrum used in Theorem~\ref{thm:parity} is no
longer available on the classical part of the construction.
Multiplying the equations by their denominators would lose the
fixed alphabet. The following scalar
sum is known from Kruglyak, Rabanovich and Samoilenko, as
reviewed in Musat and R{\o}rdam \cite[Theorem 2.2 and
Proposition 2.3]{mr}, who also give the single-group permutation
averaging argument. We include a proof for this interval as
an elementary instance
of the spectral tetris construction for tight frames
\cite{tetris}.

\begin{lemma}\label{lem:tetris}
For each rational \(\lambda\in[2,5/2]\) there are five
projections in a finite matrix algebra whose sum is
\(\lambda I\). For finitely many such scalars the same matrix
size can be used.
\end{lemma}
\begin{proof}
Choose \(d\) making \(d\lambda\) integral, using a common
multiple for a finite list. Form unit columns in \(d\) rows,
with orthogonal rows of squared norm \(\lambda\).
Proceed down the rows. If the remaining squared norm in
row \(i\) is \(r\), take \(\lfloor r\rfloor\) copies of
the unit column \(e_i\). For a remaining fraction
\(0<x<1\), take the two columns
\[
             \sqrt{x/2}\, e_i \ \pm\ \sqrt{1-x/2}\, e_{i+1}.
\]
They complete this row, have cancelling cross terms and spend
\(2-x<2\) of the next row's budget. That row can afford the
charge since \(\lambda\ge2\). The last row needs no fractional
step because all earlier columns spent an integer total and
\(d\lambda\) is an integer. The rank-one projections onto the
columns sum to \(\lambda I\).

Each row meets at most five columns. Without an incoming
pair it meets at most two singletons and one outgoing pair.
With an incoming pair its remaining budget is less than \(3/2\),
so there is at most one singleton besides the two pairs.
Give the columns
colors in order of their first row, using a color different
from all preceding columns meeting that row. Every preceding
column with intersecting support meets this first row, since
the supports are intervals. Thus five colors suffice.
The sum within each color is a projection by disjoint support.
Add zero projections to make the count five.
\end{proof}

\subsection{The fixed table}\label{sec:fixedtable}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Regard each of the \(s\) unknown projections in
Lemma~\ref{lem:affine} as the yes answer to its own binary
question. Use the ordinary questions of~\eqref{eq:ordinary}
on these \(s\) questions with \(m=2\) and the same four
signs and parity weights. Keep just the yes indicator \(f_i\)
per unknown and its four products \(d_{ji}\), since the no
indicator and its products are obtained by subtraction.
Let \(d=\sum_j (1-z_j)/2\) be the number of negative signs.
For each equation and each \(\epsilon\in\{-1,1\}\) form a group
using
\[
          w=\tfrac34 d(4-d)+\tfrac14\epsilon z_1 B_g(f).
\]
The first term is affine in the ordinary list. In fact
\(d(4-d)=3-\tfrac12\sum_{j<l} z_j z_l\), and
\(z_jz_l=4c_{jl}-2s_j-2s_l+1\).
The signed term is affine in the ordinary list, since
\(z_1 f_i=2d_{1i}-f_i\). Its expectation is zero. This
choice keeps every marginal fixed even as coefficients change.
Use \(r=5\) new binary questions per group. Use precisely the
pairing formulas~\eqref{eq:H1}--\eqref{eq:H3} with denominators
\(r,r(r-1),r^2\) in place of \(10,90,100\), respectively.

\paragraph{Validity for every parameter.}
On the unmarked parity \(2\le w\le5/2\), since there are one
or three negative signs. On the marked parity \(-1/4\le w\le13/4\).
For pairs of ordinary and new answers, the ordinary indicator
or its complement has the same mean on both parities, so the
bounds \(2\) and \(-1/4\) on \(w\), and \(r-w\ge7/4\), give
nonnegative entries. For different groups the numerator is
a product of two factors each of the form \(w\) or \(r-w\).
It is at least \(4\) unmarked and at least \(-2\) marked.
Within one group the numerators for distinct questions are
\[
             w(w-1),\quad w(r-w),\quad w(r-w),\quad
                           (r-w)(r-1-w).
\]
They are at least \(2\) unmarked and at least \(-2\) marked,
even for nonintegral \(w\). All averages are nonnegative since
\(\alpha\le1/64\). These estimates include the extreme cases
where the equations are inconsistent.

As in Lemma~\ref{lem:valid}, add a separate orthogonal space
for each group with residual Gram matrix
\[
       \frac{\mathbb E[w(r-w)]}{r(r-1)}
                  \left(I_r-\frac{\one\one^{\mathsf T}}r\right)
\]
and common component \(w/r\). This proves positive
semidefiniteness and the exact linear identity that the group
sum equals \(w\). Marginals and synchrony hold by construction.
Each entry is a polynomial of degree at most two in \(\theta\)
with rational coefficients, since the means use a fixed finite
sample space and the new expressions are affine in \(\theta\).

\paragraph{Necessity for every real parameter in the interval.}
By the ordinary product tests in Section~\ref{sec:parity},
the four signs \(Z_j\) commute with each other and with each
original projection \(F_i\). Their all-positive projection
\(\Pi=\prod_j \frac{I+Z_j}{2}\) has trace \(\alpha/8\).
Thus \(F_i'=\Pi F_i\Pi\) are projections in this corner.
Here the yes indicators alone suffice. For example,
\(s_j(1-f_i)=s_j-d_{ji}\), so no extra product test for
the complementary answer is needed.

Write \(H_{g,\epsilon,l}\) for the new projections in the
group of row \(g\) and sign \(\epsilon\). The Gram identity
for their sum holds as an operator identity, since its defect
\(X\) satisfies \(\tau(X^*X)=0\) and the trace is faithful.
On compressing, \(d(4-d)\) vanishes and \(Z_1\Pi=\Pi\). Hence
\[
 0\le \Pi\Big(\sum_{l=1}^{r} H_{g,\epsilon,l}\Big)\Pi
    =\frac{\epsilon}{4}
       \Big(b_{g0}(\theta)\Pi+\sum_i b_{gi}(\theta)F_i'\Big).
\]
The two signs force the bracket to vanish for every row on this
one corner. Only positivity of the compressed sums is used.
We have used no commutation of individual summands with
\(\Pi\). In fact their vanishing on this corner follows
\emph{afterwards} since each positive compression is bounded by
the zero sum, so \(\|H_{g,\epsilon,l}\Pi v\|^2=0\) for every \(v\).
Normalize the corner trace as in Lemma~\ref{lem:corners}.

\paragraph{Sufficiency at rational parameters.}
Take a solution of the affine equations and use its binary
projections on every marked pattern. Their pairings define
a symmetric synchronous nonsignalling table. On unmarked
patterns use the classical assignment mixture in
Lemma~\ref{lem:classical} for that table. All ordinary
pairings agree by the three-sign calculation in
Section~\ref{sec:parity}. On a marked pattern every group
expression is a scalar \(0\) or \(3\), since all equations
hold there. It is a sum of \(r\) projections using identities
and zeros. On each of the finitely many unmarked classical
atoms the expression is a rational scalar in \([2,5/2]\).
Adjoin the common finite matrix factor of Lemma~\ref{lem:tetris}
and realize each such scalar as a sum of \(r\) projections.
This factor can depend on the rational parameter. The number of
questions does not.

For each group independently permute these \(r\) projections
uniformly, using a finite direct sum. For any projections
\(J_1,\ldots,J_r\) with sum \(W\), one has
\(\sum_{l\ne j} J_lJ_j=W^2-W\) by idempotence alone.
Averaging therefore gives exactly the specified pairings within
the group, and independence gives the ordered product of group
sums divided by \(r^2\) between groups. Pairings with ordinary
questions follow by the first moment of that average.
These are all pairings of affine combinations of ordinary
variables. They are already fixed by the ordinary table.
This proves sufficiency without requiring the new projections
in a group to commute.

\paragraph{Putting the reductions together.}
Lemmas~\ref{lem:clock} and~\ref{lem:affine} use the same
finite list of operators and equations for every game.
The present table consequently has fixed size. Apply
Theorem~\ref{thm:dilute} with any one sufficiently large fixed
\(k\). Its affine transformation preserves the degree bound
and gives the strict probability estimates. Each new sign
mean is a fixed multiple of an old one, preserving constant
marginals. The equivalences
hold simultaneously in all three classes, so the hardness inputs
and promises from Section~\ref{sec:complexity} carry over.
The upper bounds there apply to all rational tables and hence
also after polynomial evaluation at rational \(\theta\).
All transformations after the string encoding evaluate a fixed
list of rational polynomials. In particular the possibly large
matrix factor in the existence proof is never computed by
the reduction. This completes the proof.
\end{proof}

\begin{corollary}\label{cor:noncompute}
In entrywise maximum norm the distance from \(p_x\) to all finite
quantum correlations has Turing degree \(0'\), the degree of the
halting problem. The same holds for distance to all synchronous
finite correlations. In both cases the input consists of a rational
\(x\in[0,1]\) and a requested positive rational error.
\end{corollary}
\begin{proof}
Distance to any set equals distance to its closure. A strict
rational upper bound on either distance can be verified by
searching dimensions and testing real feasibility, including the
synchrony equations when required. Thus a halting oracle decides
each strict comparison, and bisection in \([0,1]\) suffices.

Conversely, take the doubled halting game of
Section~\ref{sec:complexity} directly, omitting the promise
operations. Encode it by Lemma~\ref{lem:clock} and apply the
fixed table construction. Halting gives an exact finite model.
Nonhalting excludes the closure, so the distance is positive
in both conventions, using \cite[Theorem 3.6]{kps} for the
synchronous closure. Run the machine while requesting successive
approximations of error \(2^{-j}\), stopping also if an approximation
exceeds its error. Exactly one stopping condition is reached.
Every procedure supplying the approximations thus decides halting.
The same proof applies after the marginal modification in
Section~\ref{sec:bias}, which preserves both membership tests.
\end{proof}
\subsection{How much variation is needed?}

The number of questions in Theorem~\ref{thm:fixed} is large,
but the coefficient degree is best possible for the stated
many-one completeness. Choi~\cite[Section 7.1]{choicurve}
also uses the interval diagonalization below. We include the
co-c.e.\ case.

\begin{proposition}\label{prop:line}
No affine one-parameter family on a rational interval gives any
of the three many-one completeness claims of
Theorem~\ref{thm:fixed}. This obstruction concerns the preimage
of membership on rational parameters.
\end{proposition}
\begin{proof}
Each correlation class is convex by mixing. Thus its preimage
on any line is an interval, possibly empty or missing endpoints.
There is a single computably enumerable subset \(W\) of the
nonnegative integers that cannot be reduced by a total
computable map to \emph{any} interval of rationals.

Indeed enumerate the partial computable rational-valued functions
\(f_e\) and run, in parallel for every \(e\), their evaluations
at \(3e,3e+1,3e+2\). Once all three answers appear, put into
\(W\) the two indices with the least and greatest values,
breaking ties by index order. Do nothing else on that triple.
Every total \(f_e\) maps the two included indices to values
bracketing the excluded one. No interval can separate them
as required. For the co-recursively enumerable class run the
same construction but enumerate the middle index alone,
and take the complement of the enumerated set. The two
extremes are again included and the middle excluded.
Finally \(W\) also belongs to \(\Pi^0_2\). The argument
excludes even reductions required to land inside the respective
promises.
\end{proof}

An interval can still have a noncomputable endpoint. For example,
an oracle for membership in \([0,t)\) or \([0,t]\) lets one
approximate \(t\in[0,1]\) by testing successive rational midpoints.
After \(n\) queries the bracket has length \(2^{-n}\), regardless
of endpoint inclusion. This adaptive use of an oracle is allowed in
a Turing reduction. The proposition concerns many-one reductions.

\begin{corollary}\label{cor:limit}
For the curve constructed above, \(p_0\) has an exact finite
quantum realization. All the hardness results hold in every
fixed positive-radius neighborhood of \(p_0\), and even on
every fixed positive-length initial segment of the parameter
interval.
\end{corollary}
\begin{proof}
At \(\theta=0\) set \(U=V=I\), take the zero digit
\(P_0=I\), and set all remaining projections and positive
contractions in the clock system to zero. This gives a scalar
solution, hence by the constructions a finite quantum model.
For any encoded game one can lengthen the zero prefix arbitrarily.
All the proofs still apply and continuity gives the assertion.
For effectiveness one can fix a smaller rational radius and
bound each entry error by
\(\theta(\|M_1\|_\infty+\|M_2\|_\infty)\), where these are the
coefficient arrays in Theorem~\ref{thm:fixed}.
\end{proof}

\subsection{A discrete preimage and two distances}\label{sec:return}

Use the curve of Theorem~\ref{thm:fixed} with the reader in Lemma~\ref{lem:clock}, or
the variant of the table in Section~\ref{sec:bias}. Put
\(K_j=\{x\in[0,1]:p_x\in C_j^s\}\) for \(j=q,\qa,\qc\).
Here the parameter in the definition of \(K_j\) can be real.
Compare Choi~\cite[Lemma 5]{choicurve}, where each positive
code \(z\) is purely periodic with period at most \(1/z\).
Our restart digit changes the equation for a return.

\begin{readerclaim}
Each \(K_j\) is a closed countable subset of the rationals,
with zero as its only accumulation point. On rational input \(x\)
the task of approximating \(\operatorname{dist}(x,K_j)\) to
arbitrary positive rational error has the same Turing degree as
membership in \(K_j\), respectively \(0',0'',0'\). In particular
the middle distance has higher degree than the distance from the
table to the entire closure in Corollary~\ref{cor:noncompute}.
\end{readerclaim}
\begin{proof}
Take \(\theta>0\) in \(K_{\qc}\). The inverse in Section~\ref{sec:fixedtable}
extracts the clock at real parameters. Rationality there was
needed for sufficiency only. By~\eqref{eq:clockmass},
\(\tau(R)\ge\tau(H)=\theta\). Let \(R_i=U^iRU^{-i}\).
Starting from \(CR_0=\theta R_0\), suppose \(CR_i=x_iR_i\).
The digit projections reduce \(C\) and the seven intervals
\([d,d+1/2]\) for \(16C\) are disjoint. Thus a unique \(d_i\)
has \(P_{d_i}R_i=R_i\). Multiplying~\eqref{eq:cursor} on the
right by \(R_i\) and conjugating gives \(CR_{i+1}=x_{i+1}R_{i+1}\)
with
\[
      x_0=\theta,\qquad
      x_{i+1}=16x_i-d_i+\theta\mathbf1_{\{d_i=6\}}.
\]
If \(x_j\ne\theta\) for all \(1\le j\le N=\lfloor1/\theta\rfloor\),
spectral orthogonality gives \(R_0R_j=0\) throughout that range.
Conjugating by \(U^i\) makes \(R_0,\ldots,R_N\) pairwise
orthogonal, impossible since \((N+1)\tau(R)>1\).
The cursor value must return, though the argument requires
no equality of the transported projections. For some \(1\le m\le N\),
expansion of \(x_m=\theta\) gives
\[
 \theta=\frac{\sum_{i<m}16^{m-1-i}d_i}
 {16^m-1+\sum_{i<m}16^{m-1-i}\mathbf1_{\{d_i=6\}}}.
\]
Enumerating all words through length \(\lfloor1/\varepsilon\rfloor\)
therefore covers \(K_{\qc}\cap[\varepsilon,1]\) by a finite
computable list for every positive rational \(\varepsilon\).
By Corollary~\ref{cor:limit}, zero belongs to all three sets,
and any solvable game with successively longer zero prefixes
gives distinct positive members tending to zero. Local finiteness
away from zero now proves closedness, even for \(K_q\).

The list is only a necessary test. The one-digit word \(6\)
gives \(\theta=3/8\), with a scalar solution
\(U=V=R=E=P_6=I,\ C=H=K=(3/8)I\) and all other variables zero.
The word \(4\) gives \(4/15\), also a cursor return. But then
\(P_4R=R,\ AR=0,\ AP_4=EP_4\) imply \(ER=0\), contradicting
\(\tau(ER)\ge\theta^2\).

With a membership oracle, retain the members in the finite
list above \(\varepsilon\) and adjoin zero. The distance to this
finite set has error at most \(\varepsilon\). Conversely let
\(x=p/q>0\) in lowest terms and put \(N=\lfloor2/x\rfloor\).
Every member at least \(x/2\) has denominator below \(2\cdot16^N\)
by the formula. Unless equal to \(x\), it is therefore separated
from \(x\) by at least \(g=1/(2q\,16^N)\). Points below \(x/2\)
are further away than \(x/2\ge g\). Error \(g/3\) suffices to
distinguish membership from nonmembership. The degrees now
follow from Theorem~\ref{thm:fixed}, with \(0''\) denoting the
jump of the halting problem.
\end{proof}
\section{One exceptional marginal is necessary and sufficient}
\label{sec:bias}

There is a sharp boundary at exact fairness. The answer on a
single question may be biased by an arbitrarily small fixed
amount, with all other answers exactly fair.

\begin{theorem}\label{thm:bias}
For each \(\delta>0\) there is a curve as in
Theorem~\ref{thm:fixed}, with all its hardness promises, such
that just one question has a marginal different from \(1/2\),
by less than \(\delta\). In contrast, when all questions have
marginal \(1/2\), the three membership tests agree and reduce
to a positive semidefinite matrix test.
\end{theorem}

\begin{proof}
We first give the construction for any symmetric synchronous
nonsignalling binary table \(p\) with prescribed rational yes
probabilities \(r_i\). Choose \(b\ge2\) so \((b-1)r_i\) is
integral for every \(i\). Set
\[
 a=\frac{b-1}{2b},\qquad c=\frac1{2b},\qquad
 u_i=b-(b-1)r_i\in\{1,\ldots,b\}.
\]
Use new questions \(A,B_1,\ldots,B_{b+1}\) and \(X_i\)
for each old question \(i\). Define the table by mixing
the following prescriptions.
\begin{itemize}
\item With probability \(a\), all of \(A,B_j\) answer yes
and the \(X_i\) answer according to \(p\).
\item With probability \(c\) for each \(j=1,\ldots,b+1\),
\(A\) answers no, just \(B_j\) among the \(B\)'s answers yes,
and \(X_i\) answers yes exactly when \(j\le u_i\).
\end{itemize}
These rules specify every pair even when \(p\) has no joint
model. The \(B_j\) have yes probability \(a+c=1/2\), and
the \(X_i\) have yes probability \(a r_i+c u_i=1/2\).
The map is rational affine at the prescribed marginals.
It preserves the Gram condition by direct sum, using the
common unit vector for deterministic yes answers on the first
component. In a Gram representation this vector is the sum of
the two answer vectors of any one question. These sums agree
since all their pairings are one. Any realization of \(p\)
also gives a realization of the new table by direct sum.

Conversely write \(A,B_j,X_i\) for the yes projections in a
faithful tracial realization of the new table. The pairings
force \(A\le B_j\), since \(\tau(A(I-B_j))=0\).
Thus \(C_j=B_j-A\) is a projection, of trace \(c\).
For \(j\ne l\) the equality \(\tau(B_jB_l)=a\) gives
\(C_j C_l=0\). Their sum is \(I-A\) by faithfulness and
the total trace. Moreover,
\[
 \tau(C_j X_i)=\tau(B_j X_i)-\tau(A X_i)
                  =c\,\mathbf1_{\{j\le u_i\}} .
\]
The trace of \(C_jX_i\) is \(\|X_i C_j\|_2^2\), and the
corresponding trace for \(I-X_i\) is \(c-\tau(C_jX_i)\).
One of these vanishes, so \(X_i C_j=C_j X_i\) is either
\(C_j\) or zero. Consequently \(A=I-\sum_j C_j\) commutes
with all the \(X_i\). On this nonzero corner their pairings are
those of the old table, since
\[
 \tau(A X_i X_l)=\tau(X_i X_l)-c\min(u_i,u_l)
                       =a\,p(1,1\mid i,l).
\]
Lemma~\ref{lem:corners} applies in all three models.

Leave \(A\) unchanged and apply Theorem~\ref{thm:dilute} to
every other question. Use the constant function alone at \(A\).
Write \(T=2A-I\) for its sign. Index the other padded questions
(the \(B_j\) and the \(X_j\)) by \(i\), with signs \(S_i\).
Let \(c_{Ai}\) and \(c_{ij}\) denote the prescribed sign moments
for \(T,S_i\) and \(S_i,S_j\), respectively. In any realization
of the transformed table, write \(D_{i\beta}\) for its observed
second-basis signs. Since each second-basis function has mean
\(1/h\), the prescribed pairings are
\[
 \tau(TD_{i\beta})=c_{Ai}/h,\qquad
 \tau(D_{i\beta}D_{j\gamma})=c_{ij}/h^2\quad(i\ne j).
\]
By~\eqref{eq:square} and the Gram identities above,
\(S'_i=h^{-1}\sum_\beta D_{i\beta}\) is a self-adjoint unitary.
It has mean zero. Using \(N=h^2\) gives
\begin{align*}
 \tau(TS'_i)&=h^{-1}\sum_\beta\tau(TD_{i\beta})
             =Nc_{Ai}/h^2=c_{Ai},\\
 \tau(S'_i S'_j)&=h^{-2}\sum_{\beta,\gamma}
 \tau(D_{i\beta}D_{j\gamma})=N^2c_{ij}/h^4=c_{ij}\quad(i\ne j).
\end{align*}
This recovers the padded table, so the preceding corner argument
applies. In the forward map all transformed signs except \(T\)
have zero mean, and \(T\) has mean \(-1/b\). For distinct questions the absolute sign
pair moment is at most \(1/h\), so the entry error from \(1/4\)
is at most \((1/b+1/h)/4\).

Apply this construction to the fixed table before the change
of basis in Section~\ref{sec:fixed}. Its yes probabilities
belong to \(\{1/4,1/2,9/20\}\). Taking \(b-1\) a sufficiently
large multiple of \(20\) and then \(h\) sufficiently large
proves the first assertion. For example \(b=21,\ h=4\)
give \(1+31(17\,385+22)=539\,618\) questions,
exceptional yes probability \(10/21\) and entry error at
most \(25/336\) at distinct questions.

For the pair in Appendix~\ref{sec:count}, the same choice
\(b=21,\ h=4\) retains an explicit readout. The two old
marginals \(1/4,9/20\) give \(u_i=16,u_l=12\).
Thus the padded yes--yes entry before the change of basis
is \(a(9/80+(\theta-1)/1920)+12c\). Selecting a second-basis
function on both questions multiplies the sign pair moment
by \(1/16\). The final yes--yes entry is
\((16\,487+\theta)/64\,512\).

For completeness we give the fair case of
Helton et al.\ \cite[Theorem 4.4]{hmp}.
Suppose all marginals are fair. Test the elementary
probability, symmetry, synchrony and nonsignalling conditions,
including the fair marginal sums at every question pair. Write
\(G_{ij}\) for the sign pair moments. Necessarily \(G\succeq0\).
Conversely factor such a \(G\) as the Gram matrix of real unit
vectors \(v_i\) in \(\mathbb R^d\). The usual Clifford
construction gives traceless self-adjoint unitaries
\[
 \Gamma_j=Z^{\otimes(j-1)}\otimes X\otimes I^{\otimes(d-j)},
 \quad Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
They anticommute in distinct positions. Hence
\(S_i=\sum_j(v_i)_j\Gamma_j\) squares to the identity and
has normalized trace zero. The normalized trace of \(S_iS_l\)
is \(G_{il}\). This realizes the whole table in finite
dimension. For rational inputs the matrix test is effective.
\end{proof}

\paragraph{How the matrix test fails with just three questions.}
A small instance of the scalar sum obstruction
\cite[Section 2]{mr} illustrates the boundary independently
of the reduction. Let \(0<t<1\). For questions \(P,Q,R\)
use marginals \(1/2,1/2,t\), and prescribe the three distinct
yes--yes entries by
\[
          p_{PQ}=t(1-t)/2,\qquad p_{PR}=p_{QR}=t^2/2 .
\]
The entries completed by symmetry, synchrony and subtraction
are nonnegative. The covariance matrix of the three yes
indicators is the graph Laplacian with edge weights
\(1/4-t(1-t)/2,t(1-t)/2,t(1-t)/2\), respectively.
It is positive semidefinite. Adding the products of the
means and including complementary indicators gives a
positive semidefinite question--answer matrix.

In a faithful tracial realization its zero variance in the
all-ones direction would force
\(P+Q+R=(1+t)I\). Write
\(T=P+Q-I=tI-R\) and \(D=P-Q\). Then \(TD=-DT\) and
\(D^2=I-T^2\) is invertible. Conjugation by \(D\) would send
\(T\) to \(-T\). Its spectrum \(\{t,t-1\}\) has this symmetry
only when \(t=1/2\). At that value the fair case gives a finite
realization. Thus this elementary obstruction appears for every
nonzero bias, however small. It does not by itself imply
undecidability at three questions.
\section{An inverse polynomial promise gap}\label{sec:stable}

The reduction also controls approximate membership quantitatively.
Here distance is measured in entrywise maximum norm, and the
comparison set consists of \emph{synchronous} tables. The
threshold below decreases with the input size.

\begin{theorem}\label{thm:stable}
For any fixed rational \(\delta>0\), a computable reduction
from the halting problem produces a rational binary table
satisfying the probability and Gram restrictions in
Theorem~\ref{thm:membership}. On halting the table belongs to
\(C_q^s\). Otherwise its distance from \(C_{\qa}^s\) is at
least an inverse polynomial in its number of questions.
\end{theorem}

The proof in Appendix~\ref{sec:gapproof} tracks the loss in
passing to an approximately marked subspace and then rounding
the measurements. It also treats nonsynchronous approximants.
The number of questions grows in this argument.
\section{A fixed binary game with independent questions}
\label{sec:free}

The fixed curve also has a consequence for ordinary entangled
game values. The verifier below is deterministic. Its question
alphabet, answer alphabet and predicate are all fixed. Only the
probability distribution from which each question is drawn
varies.

\begin{theorem}\label{thm:free}
There are a finite question set \(\mathcal X\) and one symmetric
predicate on \(\mathcal X^2\times\{0,1\}^2\), requiring identical
answers to identical questions, with the following property.
Given a strictly positive rational probability vector \(\nu\)
on \(\mathcal X\) and a positive rational tolerance, no algorithm
uniformly computes the finite-dimensional entangled value for
the question distribution \(\nu\otimes\nu\) to that tolerance.
The same statement holds if the supremum is taken only over
synchronous finite-dimensional strategies.
\end{theorem}

\begin{proof}
Let \(L_0\) be as in Theorem~\ref{thm:fixed}, and write
\(\mathcal C=C_{\qa}^s(L_0,2)\). This is a compact convex
set. Index coordinates of a table by
\(k=(x,y,a,b)\) with \(1\le x,y\le L_0\) and \(a,b\in\{0,1\}\).
If a rational probability table \(p\) lies outside
\(\mathcal C\), there is a strictly positive rational vector
\(c\) such that
\begin{equation}\label{eq:freeseparate}
       c\cdot p>\max_{q\in\mathcal C} c\cdot q .
\end{equation}
Indeed approximate a strict separating functional by a rational
one and then add the same sufficiently large rational constant
to every coordinate. Every table has the same total sum.

Use a base question \(D_x\) for each \(x\), and two new distinct
questions \(X_k,Y_k\) for each \(k\). Associate \(X_k\) to \(D_x\)
and \(Y_k\) to \(D_y\). The predicate has three rules.
\begin{enumerate}
\item Require equal answers on every identical question pair
and on every new question paired with its associated base,
in either order.
\item On \(X_k,Y_k\), require the answers \(a,b\), respectively.
In the other order require the reversed answers.
\item Accept every remaining pair unconditionally.
\end{enumerate}
The sets of pairs in the rules are disjoint. For any positive
integer \(M\) assign weights
\[
          w(D_x)=M,\qquad w(X_k)=c_k,\qquad w(Y_k)=1 .
\]
Divide by \(Z=\sum_{u\in\mathcal X}w(u)\) to obtain \(\nu\).
Use the same distribution independently for both provers.

For a correlation \(r\) on the enlarged questions let
\[
  R_c(r)=\sum_{k=(x,y,a,b)} c_k
        \big(r(a,b\mid X_k,Y_k)+r(b,a\mid Y_k,X_k)\big).
\]
Let \(L_M(r)\) be the sum over the ordered pairs in rule one
of their disagreement probabilities times the corresponding
products of weights. Subtract from \(Z^2\) times the winning
probability the total weight of all ordered question pairs
outside rule two, namely \(Z^2-2\sum_k c_k\). The result is
exactly \(R_c(r)-L_M(r)\).

Let \(V_M(c)\) be the supremum of this expression, first for
the ordinary entangled value. It is the maximum over the compact
set of limits of finite quantum correlations on the enlarged
alphabet. We claim that
\begin{equation}\label{eq:freeconverge}
             \lim_{M\to\infty} V_M(c)
                    =2\max_{q\in\mathcal C} c\cdot q .
\end{equation}
For the lower bound copy each base measurement to all its
associated questions in any finite synchronous strategy.
All equality checks then hold and the two orders in rule two
give the same probabilities by the tracial formula.
Pass to the supremum using
\(\mathcal C=\overline{C_q^s(L_0,2)}\)
from \cite[Theorem 3.6]{kps}.

For the upper bound take maximizers, and pass along a subsequence
realizing the upper limit to a limiting correlation \(r\).
The total penalty is bounded by \(2\sum_k c_k\), by the lower
bound and \(R_c\le 2\sum_k c_k\). Every associated pair check
has weight at least a fixed positive multiple of \(M\),
and each base self-check has weight \(M^2\). Hence in the limit
all these checks hold exactly. We do not need the weights of
new-question self-checks to grow.

We justify the identifications even though a limit of entangled
strategies need not itself have a finite-dimensional realization.
In any finite projective tensor strategy on a unit vector \(\psi\),
with Alice projections \(A_u^s\) and Bob projections \(B_v^s\),
\[
 \|(A_u^s\otimes I-I\otimes B_v^s)\psi\|^2
       =\Pr\{\text{different answers}\mid u,v\}
 \qquad(s=0,1).
\]
Here there are two outputs. One can use projective measurements
by local dilation. If both \(u,D_x\) and \(D_x,D_x\)
have small disagreement, the triangle inequality bounds
\(\|((A_u^s-A_{D_x}^s)\otimes I)\psi\|\) by the sum of the
square roots of those disagreements. This bounds the change
in any joint probability when replacing Alice's \(u\) by \(D_x\),
by Cauchy--Schwarz. The same holds for Bob.
Pass these inequalities to the limit of finite strategies
defining \(r\). All tags can therefore be replaced by the
associated bases in \(R_c(r)\). The base restriction is
synchronous and belongs to \(\mathcal C\), so is symmetric.
Discarding the nonnegative penalties gives the required upper
bound. This proves \eqref{eq:freeconverge}. The same limit
holds for the synchronous supremum, since the lower bound
already used only synchronous strategies.

A uniform algorithm for either normalized value would compute
the corresponding \(V_M(c)\), since the scaling and shift are
rational and known. For any input \(p\) enumerate positive
rational \(c\) and integers \(M\), dovetailing certified tests
for the strict inequality
\[
                           2c\cdot p> V_M(c).
\]
No member of \(\mathcal C\) can pass, by the lower bound for
every \(M\). Every nonmember passes some test by
\eqref{eq:freeseparate} and \eqref{eq:freeconverge}.
This would semidecide nonmembership, contradicting
\(\Pi^0_2\)-hardness in Theorem~\ref{thm:fixed}.
\end{proof}

The tolerance is part of the input. The proof gives no
constant-gap hardness and no example of a single distribution
with an individually noncomputable value. For comparison,
Cleve, Culf and Taller \cite{cct}
prove constant-precision hardness for tilted XOR games with a
varying game description. Algorithms for fixed-size free games
with fixed-dimensional entanglement assistance, such as
Zeiss, Ko{\ss}mann, Fawzi and Berta \cite{zkfb}, impose a dimension bound. The present
supremum allows every finite dimension.

\section{Completely positive semidefinite matrices}\label{sec:cones}

A real symmetric matrix \(M\) is completely positive semidefinite
if \(M_{ij}=\tr(B_iB_j)\) for some finite list of positive
semidefinite Hermitian matrices of a common size, with ordinary
unnormalized trace. Denote the cone by \(\mathcal{CS}_+\).
Connections between quantum correlations and this cone, its
closure and its factorization rank are studied in
\cite{blp,psvw}. We include the argument needed for exact
membership of a rational matrix, since factors approximating a
synchronous table need satisfy no marginal equations themselves.

\begin{corollary}\label{cor:cpsd}
For rational matrices of a sufficiently large fixed size,
and also for variable size, membership in
\(\mathcal{CS}_+\) is \(\Sigma^0_1\)-complete and membership
in its closure is \(\Pi^0_2\)-complete. The lower bounds hold
on the positive semidefinite, entrywise nonnegative matrices
of Theorems~\ref{thm:membership} and~\ref{thm:fixed}, including their bounds on the
distinct-question entries. The finite factor size admits no
computable upper bound as a function of the input bit length on these instances.
\end{corollary}
\begin{proof}
For a synchronous table let \(M_{ij}=p(a,b\mid x,y)\), with
\(i=(x,a),j=(y,b)\). If \eqref{eq:gamegram} holds in a finite
algebra with trace density \(\rho\) central in that algebra,
take \(B_i=\rho^{1/2}F_i\).
Conversely, given a factorization, the sums
\(S_x=\sum_{i\in x}B_i\) coincide since
\(\tr(S_x S_y)=1\) for all \(x,y\), including \(x=y\).
Denote the common sum by \(S\). Within each question the
summands have orthogonal supports by trace orthogonality.
Their support projections \(F_i\) sum to the identity on the
support of \(S\), and \(B_i=S F_i=F_i S\). Thus
\(\tr(S^2\,\cdot\,)\) is a faithful trace state on the algebra
they generate there. This proves exact equivalence with \(C_q^s\).

For the closure, the forward implication from \(C_{\qa}^s\)
follows by \cite[Theorem 3.6]{kps}. Conversely suppose the Gram
entries of positive matrices \(B_i\) converge to \(M_{ij}\)
along a sequence, suppressing its index. With \(S\) the sum
for any one fixed question, the unnormalized Hilbert--Schmidt
norm satisfies
\(\|S_x-S\|_2\to0\) and \(\|S\|_2\to1\).
Set \(E_i=S_x^{-1/2}B_i S_x^{-1/2}\) on the support of \(S_x\),
adding the complementary projection to one outcome. These are
positive measurements with \(B_i=S_x^{1/2}E_i S_x^{1/2}\).

For positive \(R,T\) one has
\(\|\sqrt R-\sqrt T\|_4^2\le\|R-T\|_2\) in Schatten norms.
In a basis diagonalizing \(D=\sqrt R-\sqrt T\), each diagonal
entry of \(R-T=\sqrt R D+D\sqrt T\) has modulus at least
the square of the corresponding eigenvalue of \(D\).
Summing squares proves the estimate. Thus
\[
 \|B_i-S^{1/2}E_i S^{1/2}\|_2
 \le \|S_x^{1/2}-S^{1/2}\|_4
       \big(\|S_x^{1/2}\|_4+\|S^{1/2}\|_4\big)\longrightarrow0 .
\]
The product bound here follows from trace Cauchy--Schwarz and
\(\|E_i\|_\infty\le1\).
For all sufficiently late indices, vectorizing \(S/\|S\|_2\)
and using \(E_i\) and \(E_j^{\mathsf T}\) gives finite quantum
probabilities \(\tr(S E_i S E_j)/\tr(S^2)\) converging to \(M_{ij}\).
The limit is synchronous by hypothesis, hence belongs to
\(C_{\qa}^s\). This proves both lower bounds.
For the upper bounds, feasibility at fixed factor size and
fixed rational tolerance, including zero, is decidable by real
quantifier elimination. Use the dimension and precision
quantifiers from Section~\ref{sec:complexity}. A computable
bound on exact factor size would decide the first problem.
\end{proof}

Using real symmetric factors instead of complex Hermitian ones
gives the same two decision problems. Realify each complex
matrix by the usual block representation of complex multiplication
and divide by \(\sqrt2\) to compensate for doubling the trace.

\section{A single line through the uniform question law}
\label{sec:path}

Consider any finite symmetric binary predicate requiring agreement
on equal questions. Write \(u\) for the uniform law on its question
set and let \(\nu_t=u+tv\), where \(v\) is rational with coordinate
sum zero. For sufficiently small \(|t|\) this law has full support.
Let \(W(t)\) be the supremum of the winning probability with
independent question law \(\nu_t\otimes\nu_t\), over finite-dimensional
strategies, either unrestricted or synchronous.

Fixing a strategy before perturbing the law gives a second
notion of slope. Write its score as \(f(p)+tg(p)+t^2h(p)\).
When the finite and commuting values at zero agree at a rational
number \(w\) attained in finite dimension, put
\[
  \sigma_j=\sup\{g(p):p\text{ in model }j,\ f(p)=w\},
             \qquad j=q,\qa,\qc .
\]
Use the same convention on synchrony throughout. In particular
\(\sigma_q\) optimizes the first-order response of strategies
that are already exactly optimal at the uniform law. It can
differ from the derivative of the optimized value.

\begin{theorem}\label{thm:path}
For either convention the right derivative \(W'_+(0)\) exists.
The numbers
\[
       a+bW'_+(0)\in[0,1],\qquad a,b\in\mathbb Q,\quad b>0,
\]
obtained by varying the predicate, question set and direction,
are exactly the reals in \([0,1]\) right-c.e.\ relative to the
halting set \(K\).

More precisely, under the common-value hypothesis,
\(\sigma_{\qa}=W'_+(0)\), and the possible triples
\[
  (\alpha,\beta,\gamma)
     =(a+b\sigma_q,\ a+b\sigma_{\qa},\ a+b\sigma_{\qc})
      \in[0,1]^3
\]
for \(a,b\in\mathbb Q\), \(b>0\), are exactly the ordered triples \(\alpha\le\beta\le\gamma\)
with \(\alpha\) left-c.e., \(\beta\) right-c.e.\ relative to
\(K\), and \(\gamma\) right-c.e.\ The last slope is the right
derivative of the commuting value.

One predicate on \(M\) questions with a common rational value
attained in finite dimension at zero suffices for the entire range
of triples, simultaneously for both conventions.
Up to the rational normalization above, only one rational
\(\lambda\in(0,1)\) need vary. Three question probabilities are
\[
  \frac{1+\lambda t}{M},\qquad\frac{1+(1-\lambda)t}{M},\qquad
  \frac{1-t}{M},
\]
and the rest are \(1/M\). Three varying probabilities are necessary
for one predicate to realize the entire range. If the predicate may depend on the
target triple, just two probabilities \((1\pm t)/M\) need change.

For one fixed predicate and line with just two varying masses,
the least oracle degree for uniformly approximating \(W(1/m)\)
to prescribed precision on any tail of \(m\ge2\) is that of \(K\).
In particular there is no uniform algorithm on rational
\(0<t<\epsilon\) for any \(\epsilon\in(0,1)\).
For another such line the right derivative has degree \(K'\),
the halting problem relative to \(K\).
Both conclusions hold for each convention.
\end{theorem}

\begin{proof}
A real is right-c.e.\ relative to \(K\) if a decreasing rational
sequence converging to it can be computed with oracle \(K\).
We first record why this is an upper bound. On the compact closure
\(\mathcal C\) of the chosen strategy tables the score has the form
\(f(p)+tg(p)+t^2h(p)\), with all three functions continuous.
Danskin's maximum rule~\cite{danskin} gives
\begin{equation}\label{eq:pathslope}
 W'_+(0)=\max\{g(p):p\in\mathcal C,\ f(p)=W(0)\}.
\end{equation}
Indeed any maximizer of \(f\) gives a lower bound on the limiting
slope. For the upper bound take maximizing tables at \(t\downarrow0\).
All cluster points maximize \(f\), and the term
\((f(p)-W(0))/t\) is nonpositive.

For rational \(t\) the value is uniformly left-c.e.\ by finite
dimension search and real quantifier elimination, adding the
synchrony equations in the restricted case. Hence \(K\) computes
it to arbitrary precision. For a rational bound \(B\ge\max|h|\),
obtained by summing absolute coefficients, we have
\[
 W'_+(0)=\inf_m\left\{
 m\big(W(1/m)-W(0)\big)+B/m\right\},
\]
where \(m\) starts large enough for the laws to be positive.
Each term bounds the derivative from above by testing a maximizer
in~\eqref{eq:pathslope}. Taking successively finer rational upper
approximations and running minima proves the upper bound.

The same maximum rule holds on the compact commuting set.
Under the common-value hypothesis the optimizing sets are nested.
The strict lower cut of \(\sigma_q\) is enumerable by exact
feasibility with \(f=w\) at each dimension. For \(\sigma_{\qc}\)
apply the commuting moment tests of Section~\ref{sec:complexity}
with \(f=w\) and \(g\ge r\), adding synchrony if required.
Some level fails exactly when \(r>\sigma_{\qc}\). This proves
all the upper bounds.

\paragraph{Two marginal probabilities on a fixed face.}
We need the following refinement of the construction in
\cite[Theorem 1, Sections 6--7]{forcedpaper}. For one fixed
system of rational affine rows on projections, set
\begin{equation}\label{eq:pathface}
 \begin{aligned}
 L(p)&=\sum_g\Big\|b_{g0}I+\sum_{i=1}^n b_{gi}F_i\Big\|_2^2,\\
 H(p)&=h_0+h_1x_1(p)+h_2x_2(p),\qquad x_i(p)=\tau(F_i),\\
 h_0&=-255,\qquad (h_1,h_2)=3\cdot256s(2,-s).
 \end{aligned}
\end{equation}
Here \(F_i\) is the affirmative projection at question \(i\)
of a synchronous binary table. For each target triple, a positive
rational \(s\) makes the three suprema of \(H\) on \(L=0\)
in \(C_q^s,C_{\qa}^s,C_{\qc}^s\) exactly \(\alpha,\beta,\gamma\).
The zero set meets the finite model. Only \(H\) depends on \(s\).

For clarity we give the refinement from the first version of~\cite{forcedpaper}.
It is also proved in the companion's second version.
Before its affine conversion, the two readouts in~\cite[Section 7]{forcedpaper}
are traces of positive contractions \(W_1,W_2\).
Adjoin, for each \(W_i\), a projection \(P_i\), a positive
contraction \(B_i\) and a unitary \(U_i\) with
\[
           W_i-P_i=U_i^* B_i U_i-B_i .
\]
This preserves the upper bounds by taking traces.
The finite witnesses in~\cite[Section 6.3]{forcedpaper} have
scalar rational \(W_i\) since both the input point and the
finite output are rational. For \(W_i=\rho I\), \(\rho=r/d\),
take an extra \(d\)-dimensional factor with forward cyclic shift
\(U_i\). Use diagonal entries \(\{j\rho\}\) for \(B_i\)
and \(\lfloor(j+1)\rho\rfloor-\lfloor j\rho\rfloor\)
for \(P_i\), \(0\le j<d\), where braces denote fractional part.
Successive differences give the equation exactly, including
the last step. In the two limiting constructions the scalar
readouts on the grids may be irrational. Approximate each by
a rational within \(1/d\) with denominator \(d\) tending to
infinity. The errors vanish in the same tracial ultraproduct.
Thus all lower bounds survive. The use of rational scalars
at the finite stage matters, since normalized matrix trace
of a projection must be rational.

Use the affine conversion of Lemma~\ref{lem:affine} on this
enlarged system. For \(U=2P_i-I\) the graph projections of
\(1\) and \(U\) in the first two corners commute. Their product
in the identified corners is
\(\tfrac12\left(\begin{smallmatrix}P_i&P_i\\P_i&P_i\end{smallmatrix}\right)\),
with zero third block. Name the product by adding a partition
of the identity into four projections \(J_{ab}\), with the two
graph projections equal to \(J_{10}+J_{11}\) and
\(J_{01}+J_{11}\). Orthogonality forces \(J_{11}\) to be their
product and joint spectral projections give the converse.
Thus its trace is one third the original trace of \(P_i\).
Number the two resulting questions first. This gives
\eqref{eq:pathface}, including the factor of three.

\paragraph{A uniform binary test for the face.}
Use \(N\) copies of each question \(i\), denoted \((i,r)\) with
\(r\in\mathbb Z/N\mathbb Z\). We build a symmetric deterministic
predicate whose maximum under uniform independent sampling is
rational and whose maximizing tables identify the copies and
satisfy the constraint in~\eqref{eq:pathface}. The main issue is that
the players can use different measurements for different copies.

For an arbitrary strategy write \(u_{ir},v_{ir}\) for the
two affirmative projection vectors on the state \(\psi\), taking
real parts of inner products. We can use a pure state and projective
measurements by purification and local dilation.
For commuting binary effects use a separate ancillary qubit
per player. The projection with diagonal blocks \(A,I-A\)
and off-diagonal blocks \(\sqrt{A-A^2}\) dilates \(A\)
and preserves cross commutation. Superscript \(1\)
denotes the same vector, while \(u_{ir}^0=\psi-u_{ir}\) and
\(v_{ir}^0=\psi-v_{ir}\). Thus the joint probabilities are
\(\langle u_{ir}^a,v_{js}^b\rangle\). The same vector description
holds on the closure by taking limits of the finite Gram matrices.
Bars denote averages over copies. Put
\[
 \Delta_i=\frac1{N^2}\sum_{r,s}\|u_{ir}-v_{is}\|^2,\qquad \Delta=\sum_i\Delta_i .
\]
This is the mean disagreement for group \(i\), summed over groups
in \(\Delta\). Expanding the squares gives
\[
 \Delta_i=\|\bar u_i-\bar v_i\|^2+
 \frac1N\sum_r\|u_{ir}-\bar u_i\|^2+
 \frac1N\sum_s\|v_{is}-\bar v_i\|^2 .
\]
Write \(q\) for the symmetric table
\[
 q(a,b\mid i,j)=\tfrac12\big(
 \langle\bar u_i^a,\bar v_j^b\rangle+
 \langle\bar v_i^a,\bar u_j^b\rangle\big).
\]
It is nonsignalling by independent averaging and interchange of
players. Extend \(L\) to \(L_0(q)\) by expanding the squares,
using \(q(1,1\mid i,j)\) for distinct indices and the common
affirmative marginal for both \(\tau(F_i)\) and \(\tau(F_i^2)\).
With \(U_g=b_{g0}\psi+\sum_i b_{gi}\bar u_i\) and \(V_g\)
defined using \(\bar v_i\), this gives
\[
 L_0(q)=\sum_g\left(\langle U_g,V_g\rangle+
                     \tfrac12\sum_i b_{gi}^2\Delta_i\right)
        \ge -C_0 \Delta,\qquad C_0=\tfrac12\sum_{g,i\ge1} b_{gi}^2 .
\]
Indeed the marginal exceeds the averaged diagonal joint entry
by \(\Delta_i/2\). Also \(2\langle U_g,V_g\rangle\ge-\|U_g-V_g\|^2\),
and Cauchy--Schwarz bounds the squared difference by
\(\Delta\sum_{i\ge1}b_{gi}^2\).

Express each marginal against another question. By symmetry,
clearing denominators and adding multiples of the pair
normalizations gives integers \(d>0,A\) and nonnegative integer
weights \(w_{ijab}\) such that
\[
             A-dL_0(q)=\sum_{i<j,a,b}w_{ijab}q(a,b\mid i,j).
\]
Write \(T=\sum_{i<j,a,b}w_{ijab}\) and choose \(N>T+2dC_0\).
Within each group require equality on all ordered pairs.
Between groups \(i<j\), allocate one distinct shift \(\kappa\) modulo
\(N\) per unit of weight for this pair. For a unit of \(w_{ijab}\)
test for answers \(a,b\) on all pairs \((i,r),(j,r+\kappa)\), reversing
the test in the other order. Reject unallocated pairs between groups.

Let \(S\) denote the sum of winning probabilities over all ordered
pairs of copies, without normalization. The within-group part is
\(nN^2-N^2\Delta\). A shift contributes \(2Nq(a,b\mid i,j)\) up to
an error of absolute value at most \(N(\Delta_i+\Delta_j)\). Indeed in one
orientation the error is
\[
 \sum_r\langle u_{ir}^a-\bar u_i^a,
                   v_{j,r+\kappa}^b-\bar v_j^b\rangle .
\]
It is bounded by \(N(\Delta_i+\Delta_j)/2\) by the variance identity,
and the reversed orientation has the same bound. Therefore
\[
 S\le S_0-N(N-T-2dC_0)\Delta,\qquad S_0=nN^2+2NA.
\]
If \(\Delta=0\), both players and all copies of each question have the
same vectors. Restricting to one copy per question gives a
synchronous table \(p=q\) in the same model, and then
\(S=S_0-2NdL(p)\). Conversely any \(p\) on the face gives
\(S=S_0\) by copying its questions. For closure strategies the synchronous and ordinary
approximations give the same synchronous limiting set by \cite[Theorem~3.6]{kps}. Thus equality \(S=S_0\) is equivalent
to \(\Delta=0\) and membership of the restricted table in the face.

\paragraph{Balancing the marginal tests.}
Add four distinct auxiliary questions \(A_1,A_2,C,E\), giving
\(M=nN+4\) questions. Use the three varying masses in the statement
on \(A_1,A_2,C\), respectively. Against every copy of question
one, \(A_1\) requires the copy to answer one, and \(E\) requires
it to answer zero. Against every copy of question two, \(A_2\)
requires the copy to answer zero, and \(E\) requires it to
answer one. Ignore the auxiliary answer in these tests and use
both orientations. Require equal answers on identical auxiliary
questions and accept all remaining pairs involving auxiliaries.

At \(t=0\) the complementary tests against each designated group
lose exactly \(2N\) in the sum over ordered pairs, regardless of
the strategy, by nonsignalling. The auxiliary self-tests can always
be passed by deterministic answers. Consequently
\[
             W(0)=\frac{M^2-(nN)^2+S_0-4N}{M^2}.
\]
Every maximizer has \(S=S_0\) and passes all auxiliary self-tests.
Every table on the face extends to such a maximizer. On a
maximizer the only varying losses come from \(A_1,A_2\), with
conditional losing probabilities \(1-x_1(p),x_2(p)\), respectively.
Take \(c=h_1-h_2>0\) and \(\lambda=h_1/c=2/(2+s)\).
For each uniform maximizer \(p^*\) with restricted table \(p\),
\[
 g(p^*)=\frac{2N}{M^2}
   \big(\lambda x_1(p)-(1-\lambda)x_2(p)-\lambda\big),
 \qquad
 H(p)=h_0+c\left(\lambda+\frac{M^2}{2N}g(p^*)\right).
\]
This gives the same positive rational affine transformation
in all three models. The finite witnesses give exact uniform
maximizers, so the common-value hypothesis holds. The triple
classification follows. Taking \((0,\beta,1)\) proves the
single derivative assertion as well.

For a fixed predicate, changing only two masses gives finitely
many directions up to positive rational multiples, since the
two increments sum to zero. Each direction supplies just one
slope up to such scaling. Its rational affine transforms contain
at most one number \(1/\sqrt{p}\) with \(p\) prime. Indeed an
identity \(1/\sqrt p=a+b/\sqrt q\) for distinct primes and
rational \(a,b\), \(b\ne0\), would force \(a=0\) by squaring,
then \(q/p=b^2\), which is impossible. These numbers are all
computable, proving necessity.

\paragraph{Two varying masses for an individual triple.}
Choose positive integers \(k_1,k_2\) in ratio \(2:s\) and
take \(N\) also at least \(\max(k_1,k_2)\). Use two auxiliary
questions of masses \((1\pm t)/M\), now \(M=nN+2\).
Against \(k_1\) selected copies of group one require answers
one and zero, respectively. Against \(k_2\) selected copies of
group two require zero and one. Use both orientations and keep
the auxiliary self-tests, accepting all remaining pairs involving
the auxiliaries. At zero these cross-tests lose
\(2(k_1+k_2)/M^2\) for every strategy. All maximizing copies in
a group still agree. The slope at a maximizing table is
\[
  \frac{2}{M^2}\big(k_1(2x_1-1)+k_2(1-2x_2)\big).
\]
Its linear part is a positive rational multiple of that of \(H\).
This proves the two-mass variant.

\paragraph{A twelve-question example.}
Consider the single row \(F_1-F_2=0\). Then \(L_0(q)\) is
the probability of unequal answers between the two questions.
Use \(A=d=1\), one shift each for \(00,11\), \(T=2\),
\(C_0=1\) and \(N=5\). Thus \(S_0=60\). Take
\((k_1,k_2)=(3,2)\), so \(M=12\). At zero the value is
\[
             \frac{60+(144-100)-2(3+2)}{144}=\frac{94}{144}.
\]
The two marginals agree at every maximizer, say \(x_1=x_2=x\).
The slope is \(2(2x-1)/144\). Always answering zero or always
answering one on the base questions gives the two endpoints,
and shared randomness gives the interval between them.
The two strategies give the following scores, multiplied by
\(144\). The selected tests involve three copies of the first
question and two of the second.
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Contribution & Always zero & Always one\\
\midrule
Within groups & 50 & 50\\
Between groups & 10 & 10\\
Selected auxiliary tests & \(10-2t\) & \(10+2t\)\\
Remaining auxiliary pairs & 24 & 24\\
\midrule
Total & \(94-2t\) & \(94+2t\)\\
\bottomrule
\end{tabular}
\end{center}
The right derivative picks the larger slope. The example
illustrates the calculation. The noncomputability comes from the
choice of face in~\eqref{eq:pathface}.

\paragraph{Two oracle degrees.}
For a set \(D\) put \(d(D)=\sum_{e\in D}4^{-e-1}\).
It has the degree of \(D\), since the entire tail after each
base-four place is at most one third of that place.
First take \(\beta=d(K)\), a left-c.e.\ real computable in \(K\).
Any oracle uniformly approximating the values on a tail of
\(1/m\) makes the derivative right-c.e.\ relative to that oracle
by the infimum formula above, since \(W(0)\) is rational and
discarding finitely many terms does not change the infimum.
The positive affine normalization gives the same upper
approximations for \(\beta\). Together with its computable lower
approximations these compute \(\beta\), hence \(K\). The reverse
bound follows from finite dimension search as before. This
concerns uniform approximation and makes no assertion about
noncomputability at a particular positive rational parameter.

Finally take \(\beta=2/3-d(K')\), right-c.e.\ relative to \(K\)
and of degree \(K'\). Its realization gives the claimed degree
of the derivative even though \(K\) suffices for the values.
\end{proof}

\clearpage
\begin{corollary}\label{cor:firstorder}
One fixed binary game and a line with two varying probabilities
have the following properties for either convention. A single
finite strategy is optimal at zero and stays within \(O(t)\)
of \(W(t)\) for \(t>0\) small. Yet for every computable sequence
of positive rationals \(t_j\to0\) in \((0,1)\),
\begin{enumerate}
\item no computable rational sequence approximates \(W(t_j)\)
with error \(o(t_j)\),
\item no computable bound on local dimensions as a function of
\(j\) suffices to achieve error \(o(t_j)\).
\end{enumerate}
Any strategies attaining such accuracy have unbounded dimension,
even along every subsequence.
\end{corollary}
\begin{proof}
Take the two-mass construction for
\((0,2/3-d(K'),1)\). Its rational value at zero is attained
by a synchronous finite strategy. The score polynomials have
uniformly bounded derivatives near zero, giving the stated
\(O(t)\) estimate. If rational \(r_j\) had the smaller error,
\((r_j-W(0))/t_j\) would converge to \(W'_+(0)\).
Every limit of a computable rational sequence is computable
with \(K\). Indeed \(K\) can decide whether any two terms
beyond a proposed index differ by more than a given rational
tolerance. Here the derivative has degree \(K'\).
A computable dimension bound would give the forbidden \(r_j\)
by optimizing at those dimensions to accuracy \(t_j^2\) by
real quantifier elimination.

Finally, if dimensions stayed bounded along a subsequence,
compactness at bounded dimension would give a further limit
table \(p\) with \(f(p)=W(0)\). Since \(f\le W(0)\), dividing
the scores minus \(W(0)\) by \(t_j\) gives
\(W'_+(0)\le g(p)\le\sigma_q\), contradicting
\(\sigma_q<\sigma_{\qa}\).
\end{proof}
\section{Scope and verification}

Fixed size here means a finite constant independent of the input
game. The construction makes that constant large. It gives no
estimate of the smallest number of questions for which these
phenomena occur. Appendix~\ref{sec:count} counts the questions
in one implementation. The probabilities are supplied exactly. The
quantitative statement in Section~\ref{sec:stable} concerns
the growing alphabet and a shrinking tolerance. The hardness
at fixed size holds arbitrarily near a finite quantum table,
so one cannot infer a uniform noise margin there.

The companion paper~\cite{forcedpaper} reuses parts of the tracial
formulation, the game reduction, the reader and the graph construction,
including common text and proofs. Its fixed-face classification
also covers the numerical triple in Appendix~\ref{sec:oneface}.
Section~\ref{sec:complexity} now uses the two uniform
forced-agreement constructions in that paper for the closure
and commuting lower bounds. Only Section~\ref{sec:path}
uses its classification on a fixed face. The finite halting
reduction, the growing gap estimate and the direct construction
in Appendix~\ref{sec:oneface} require neither result.

Ahmet Duman directed the research. OpenAI Codex developed much
of the mathematics, drafted the text and ran finite checks.
The checks concern finite examples. No independent human
proof review is claimed.

\appendix
\section{One exposed face with two noncomputable optima}
\label{sec:oneface}

The failure of a uniform algorithm to compute a function does
not by itself exhibit an individual noncomputable value. We
give such values for one fixed constrained optimization problem.
The constraint is a single rational linear equality exposing
a face. Keeping this constraint exact is essential.
For comparison, Choi~\cite[Theorems 1--2]{choiforce}
classifies answer probabilities that are the same at \emph{every}
perfect spatial strategy. Here the objective may vary on the
face and we ask for its supremum.
The numerical triple below is a special case of
\cite[Theorem 1]{forcedpaper}. We give a direct construction
without conditional game tests. It identifies the readout
projections and yields the penalty statement in
Corollary~\ref{cor:onepenalty}.

\begin{theorem}\label{thm:oneface}
For a fixed number of binary questions there are rational linear
functionals \(L,H\) of the probabilities, with \(L\ge0\) on
\(C_{\qc}^s\), and a noncomputable real \(0<\gamma<1/3\) such that
\begin{align*}
 \sup\{H(p):p\in C_q^s,\ L(p)=0\}&=\gamma,\\
 \max\{H(p):p\in C_{\qa}^s,\ L(p)=0\}
  =\max\{H(p):p\in C_{\qc}^s,\ L(p)=0\}&=1-\gamma.
\end{align*}
The first supremum is not attained. Both optima compute the
halting set, and the zero face meets all three classes.
\end{theorem}

\begin{proof}
Let \(K\subset\{0,1,\ldots\}\) be a computably enumerable set of the
Turing degree of the halting problem, with infinitely many
members and nonmembers. Put
\[
            \gamma=\sum_{e\in K}4^{-e-1}.
\]
An oracle giving arbitrarily accurate approximations to this real
decides \(K\) one digit at a time. After the earlier digits are
removed, the contribution from indices greater than \(e\) is at
most \(4^{-e-1}/3\), separated from the contribution of digit
one at \(e\). The same holds for \(1-\gamma\).

We construct a fixed system of polynomial equations with real
rational coefficients on projections, unitaries and positive
contractions, maximizing the trace of a positive contraction
\(Y\). We use two versions of a computation, then allow a
central choice between them. All inequalities below on self-adjoint
polynomials are polynomial constraints of the indicated
kind. For a bounded polynomial \(D\) required to be positive,
write \(D=cP\) with \(P\) a fresh positive contraction and \(c\)
a rational upper bound on its norm, available from the coefficients.
A self-adjoint register in \([-I,I]\) is \(2P-I\).

\paragraph{The computation.}
Fix a deterministic nonhalting tape machine which enumerates \(K\)
without repetitions, by dovetailing the computations. For each
new index \(e\) it emits a start signal, then \(e\) division
signals and one addition signal. These can be distinguished by a
finite expansion of its control. There are two additional scalar
registers \(S,W\), initially zero. A start sets \(W=1/4\).
A division replaces \(W\) by \(W/4\). An addition replaces
\(S\) by \(S+W\). Other entries are copied. Let \(s_t\) be the
value of \(S\) after \(t\) steps from the blank start.
Thus \(s_t<\gamma\) for every \(t\), with \(s_t\uparrow\gamma\).

For clarity, one computational step uses fixed polynomial equations.
The current registers, including control, tape codes and \(S,W\),
are required to commute at the same time. This pairwise
commutation includes both sets of top-digit projections and
both remainder variables below. These are also current registers
for every later commutation requirement. Represent the finite
control by projections summing to the identity. Split a two-sided
tape into two stacks, the right one starting at the head, the left
one immediately to its left. For alphabet digits \(1,\ldots,m\)
and integer \(b>2m+1\) a stack code is
\(\sum_{j\ge1} d_j b^{-j}\). In both stacks use the relation
\[
           bT=\sum_{d=1}^m dP_d+T',\qquad
           \sum_{d=1}^m P_d=I,\qquad 0\le T,T'\le I/2 .
\]
The \(P_d\) are projections. The intervals for different top
digits are disjoint. The blank stack has rational code
\(d_{\rm blank}/(b-1)\). A pop gives \(T'\). A push of digit
\(a\) gives \((aI+T)/b\). On a right move push the written
digit onto the left stack and pop the right. On a left move
pop both, then push the written digit and the old left top
in that order onto the right remainder. A stationary move
replaces the right top. The next values for the two stacks,
control projections and scalar registers are therefore polynomials
\(F_B\) in the current registers. For each \(B\), sum its
instruction values multiplied by the corresponding products of
the control and two top-digit projections.

Introduce a unitary \(U\) for time, a speed \(0\le X\le I\),
a counter \(0\le D\le I\) and a restart projection \(R\).
Take \(X,Y\) to commute with each other, the current registers and
\(U,D,R\), and take \(D,R\) to commute with one another and
with all current registers. Impose
\begin{align}
 U^*D U&=(D+X)(I-R), \qquad DR\ge R/2,\label{eq:faceclock}\\
 U^*B U&=B_{\rm init}R+(I-R)F_B .
 \label{eq:facestep}
\end{align}
Here \(B\) ranges over the control projections, stack codes and
\(S,W\), and \(B_{\rm init}\) is the corresponding scalar initial
value. The top-digit and remainder variables are recovered at
each time from the stack code equations. No commutation between
different times is used.

We record how these equations work in any nonzero unital
representation with \(X=xI\), \(x>0\). The projection \(R\)
cannot vanish, since otherwise iteration would give
\(U^{-t} D U^t=D+txI\), contradicting boundedness.
Write \(B_t=U^{-t}BU^t\) for any variable. On the initial
\(R\) subspace, \(D_1 R=0\) and \(B_1 R=B_{\rm init}R\).
While \(D_{t+1} R=txR\) with \(tx<1/2\),
the inequality in~\eqref{eq:faceclock} and commutation of
\(D_{t+1}\) with \(R_{t+1}\) give \(R_{t+1} R=0\).
Consequently the next step advances the counter by \(x\) and
executes the true instruction. Indeed an actual scalar tape
code on this subspace determines its unique digit projection by
the disjoint intervals, and then determines its scalar remainder.
Inductively \(S_{t+1}R=s_tR\) for \(tx<1/2\).
This argument uses only scalar restrictions to the initial
subspace and says nothing about the machine outside it.

\paragraph{A rotation register.}
Use commuting self-adjoint contractions \(Z_1,Z_2\) with
\(Z_1^2+Z_2^2=I\), commuting also with \(U,R,D,X,Y\)
and the current computational registers. Introduce a unitary
\(V\) commuting with \(Y\). Write
\[
  A_1=V^* Z_1 V-(3Z_1-4Z_2)/5,\qquad
  A_2=V^* Z_2 V-(4Z_1+3Z_2)/5 .
\]
The complex notation \(Z=Z_1+i Z_2,\ \zeta=(3+4i)/5\)
is only for the proof. The equations \(A_1=A_2=0\) express
\(V^* Z V=\zeta Z\) for a unitary \(Z\). The number \(\zeta\)
has infinite order because \(\zeta+\overline\zeta=6/5\)
is a nonintegral rational number and hence cannot be an
algebraic integer. Exact rotation is therefore impossible in
any positive finite dimension, by taking determinants.
Its powers are dense in the circle, since an infinite closed
subgroup of the circle is the whole circle. Positive powers alone
suffice. Indeed for arbitrarily large \(N\) we can make
\(\lvert1-\zeta^N\rvert\) arbitrarily small by pigeonholing
powers into short arcs and taking their quotient. Such \(N\)
cannot stay bounded because no power equals one. Consequently
negative powers are limits of positive powers.

There is a useful rational approximation. In dimension \(N\)
take \(Z\) diagonal with entries \(\zeta^j\), \(0\le j<N\),
and let \(V\) be the cyclic forward shift. Then
\(V^* Z V-\zeta Z\) vanishes except at the last entry, where
it is \(1-\zeta^N\). Both real coordinates are rational on this
grid, and \(Z\) never takes the value \(-1\). In particular
\(A_1^2+A_2^2\le |1-\zeta^N|^2 I\).
An \(N\) above any prescribed lower bound meeting any positive
rational tolerance can be found by exact rational comparison
of squared distances.

\paragraph{First version, finite computations.}
Require
\[
  VX=XV,\qquad A_1^2+A_2^2\le X^2,\qquad
  DR=R,\qquad Y\le I/3,\qquad YR=SR .
\]
In a finite model, \(X\) is central in the generated algebra
of the displayed variables and has no zero eigenspace. Such
an eigenspace would carry an exact rotation. On each joint
\(X,Y\) eigenspace use \(X=xI,\ Y=yI\). The restart argument
now continues as long as \(tx<1\), since \(D R=R\).
The first \(k\) with \(kx\ge1\) must satisfy \(kx=1\) by the
counter bound. On the initial \(R\) subspace the counter at time
\(k+1\) is the identity, so the corresponding restart must occur.
Indeed on its complement the update would exceed the identity,
by \eqref{eq:faceclock}. Thus \(y=s_k\) by the terminal test
\(YR=SR\) at that time. Every finite model has
\(\tau(Y)<\gamma\).

Conversely for each integer \(k\ge1\) take \(x=1/k,\ y=s_k\).
Use a time register with positions \(t=0,\ldots,k\),
\(U\) the cyclic forward shift, \(D[t]=t/k\) and \(R\)
selecting \(k\). Use the actual initial computation through
step \(k\) in its diagonal entries. On an independent finite
register use the rational approximation above, choosing
\(N\) so that \(\lvert1-\zeta^N\rvert\le x\).
Then \(A_1^2+A_2^2\le x^2 I\), as required.
This gives the stated finite supremum. The cap \(Y\le I/3\)
remains valid in either larger class.

\paragraph{Second version, checking all prefixes.}
Here require instead
\[
      A_1=A_2=0,\qquad X=(I+Z_1)/2,\qquad Y+S\le I.
\]
There is no requirement that \(X\) commute with \(V\).
This version admits no nonzero finite-dimensional solution.
In any solution and for any \(y\) in the spectrum of \(Y\),
the joint spectrum of \(Y,Z\) contains \((y,z)\) for every
unit complex number \(z\). In fact the projection of the joint
spectrum onto the first coordinate is the spectrum of \(Y\).
Conjugation by \(V\) rotates the second coordinate through a
dense orbit, and the joint spectrum is closed.

For the next argument omit \(V\) and work in the unital \(C^*\)-algebra
generated by the other displayed variables. The algebra
generated by \(Y,Z\) is central there. Evaluation at \((y,z)\)
extends to a state by Hahn--Banach. In its cyclic representation
\(Y,Z\) act as the prescribed scalars. Indeed the differences
from these scalars annihilate the cyclic vector and are central.
The computation equations still hold, and the representation
is nonzero. Choose \(z\) so that
\(x=(1+\operatorname{Re}z)/2>0\) is arbitrarily small.
For every fixed \(t\) we can ensure \(tx<1/2\).
The restart argument then gives \(y+s_t\le1\).
Passing to the limit proves \(Y\le(1-\gamma)I\) in the original
solution. No trace disintegration or computability of a point
of the spectrum is needed.

This upper bound is attained in the tracial ultraproduct class.
For integer \(n\ge1\) choose increasing \(N=N_n\) with
\(\lvert1-\zeta^N\rvert\le2^{-n}\). Use the preceding grid of
positive speeds \(x_j=(1+\operatorname{Re}\zeta^j)/2\).
Let \(k_j=\lceil1/(2x_j)\rceil\). Give every site an auxiliary
space of the same dimension, a common multiple of the integers
\(k_j+1\). Within site \(j\) use copies of the cyclic computation
of length \(k_j+1\), now with \(D[t]=t x_j\) and restart at
\(k_j\). We have \(1/2\le k_j x_j\le1\), by considering
\(x_j\ge1/2\) and \(x_j<1/2\) separately. Let \(V\) shift
the entire sites cyclically, identifying their equal auxiliary
dimensions. There is no commutation requirement between \(U\)
and \(V\).

Put
\[
             m_n=\max_{0\le j<N_n} k_j,\qquad
             Y_n=(1-s_{m_n})I .
\]
Every computation satisfies \(Y_n+S\le I\) by monotonicity.
The integers \(m_n\) tend to infinity, since the grid contains
an increasing initial segment of a dense orbit approaching
\(-1\). Thus \(Y_n\) converges in its scalar coefficient to
\(1-\gamma\). All matrices described at each stage are computable
with rational real and imaginary parts. The finite systems
satisfy all equations except the two rotation equations, whose
errors are at most \(2^{-n}\) in operator norm. The quotient
of Lemma~\ref{lem:corners} gives an exact solution in type
\(\qa\), hence also in type \(\qc\).

\paragraph{A single face and objective.}
Combine the versions using a projection commuting with all the
displayed variables. Impose the common equations globally and
the two extra lists in its complementary corners. These are
still finitely many rational polynomial equations, multiplying
each additional equality by its corner projection and using
positive slack variables in the indicated corner for inequalities.
The choice projection may be zero or the identity. Every
nonzero corner solves its version. Since the objective is
\(\tau(Y)\), it averages the corner values. The first version
is necessary in finite dimension and the second attains the
larger optimum in the two other classes.

Apply the proof of Lemma~\ref{lem:affine} to this fixed system,
with no parameter. For each resulting projection variable use
a binary question. If the affine equations are \(B_j(F)=0\),
put
\[
                    L=\sum_j \tau(B_j(F)^*B_j(F)).
\]
This is a rational linear functional of the table, using the
normalization to express constants. It is nonnegative and
its zero face imposes exactly the equations by faithfulness.
The face is proper, since the assignment with every yes
projection zero violates the three-corner partition equation.

In the notation of Lemma~\ref{lem:affine}, let \(u\) be the
letter for \(Y=(2I+u+u^*)/4\) and take
\[
      H=\tfrac12+\tfrac34\,\tau\big(T_{12}(u)T_{12}(1)\big).
\]
This is another rational linear functional of the table.
On the face the three equivalent corners each have trace \(1/3\),
so the product trace in this formula is \(2/3\) times the real
part of the normalized first-corner trace of \(U_u\).
Thus \(H\) is exactly the original \(\tau(Y)\), in both directions
of the conversion. This proves the theorem.
\end{proof}

The constraint matters here. An unconstrained linear functional
has the same supremum on a set and on its closure. In the
displayed example intersecting with one exposed face and
taking the closure give different sets.

\begin{corollary}\label{cor:onepenalty}
For the same fixed \(L,H\), both
\[
 \sup_{\substack{p\in C_q^s\\L(p)\le 2^{-n}}}H(p)
 \quad\text{and}\quad
 \sup_{p\in C_q^s}\big(H(p)-nL(p)\big)
\]
decrease to \(1-\gamma\) without a computable convergence
modulus. No finite nonnegative penalty coefficient gives that
limit exactly. The finite moment upper bounds on the constrained
commuting optimum have no computable convergence modulus either.
\end{corollary}
\begin{proof}
The first two expressions are nonincreasing. They are at least
\(1-\gamma\) for every \(n\), by approximating an optimal
\(C_{\qa}^s\) point by synchronous finite-dimensional ones.
Near maximizers with errors tending to zero have \(L\to0\)
in both problems, in the second because \(H\) is bounded.
Taking a convergent subsequence in \(C_{\qa}^s\) gives the
matching upper bound in the limit.

Both expressions are uniformly approximable from below by
enumerating finite dimensions and testing strict rational lower
bounds by real quantifier elimination. In contrast, \(1-\gamma\)
is approximable from above by enumerating the halting set,
and cannot also be approximable from below, since it is
noncomputable. Thus neither expression equals its limit at a
finite index. Monotonicity excludes equality for any finite
nonnegative real penalty as well. A computable convergence
modulus \(n(j)\) for errors at most \(2^{-j}\) would give
approximations from below to the limit by taking the supremum
over \(j\) of the values at \(n(j)\) minus \(2^{-j}\).
Finally the truncated commuting moment problems in
Section~\ref{sec:complexity} with \(L=0\) have uniformly
computable optima by compactness and real quantifier elimination.
Their nonincreasing upper bounds converge by the same diagonal
argument as there. A computable modulus would compute
\(1-\gamma\).
\end{proof}

The construction also supplies an explicit computable sequence
of finite projection tables \(p_n\) with
\[
    0<L(p_n)\le C\,4^{-n},\qquad
    H(p_n)=1-s_{m_n}\longrightarrow1-\gamma
\]
for a fixed rational \(C>0\). Indeed take the second-version
matrices above, make the version choice exactly, and choose
the auxiliary positive contractions for all true inequalities.
Convert by the construction of Lemma~\ref{lem:affine} using
actual unitary products at every multiplication step. The
partition, block and product equations are then exact. Among
the expanded linear equations only those coming from the two
rotation defects can have error. Their off-diagonal blocks
are precisely the fixed rational rescalings of those defects,
with adjoints in the opposite positions. The displayed bound
on \(L\) follows by their operator norms. The identity for
\(H\) uses only the exact block construction. Its value is
strictly greater than the optimum on the face, so \(L>0\).
All resulting projection entries may be taken real algebraic
in their real and imaginary parts by finite-dimensional
positive square roots and matrix operations. The calculation
need not be efficient.

\section{Question counts and exact entries}\label{sec:count}

Here is one size bound, with conventions to reproduce it. Use
the fixed construction directly, without first making a
variable-size correlation table. Count every equation in
Lemma~\ref{lem:clock} once, including each of the seven cursor
commutations, and include the digit partition. There are \(37\).
The two unitaries and their adjoints give four letters, the
seven positive contractions give fourteen, and the ten projections
give ten self-adjoint letters. Expand using distributivity.
Combine identical words and delete zero coefficients, keeping
\(\theta\) symbolic. Take the empty word, the 28 letters,
and all nonempty prefixes of every remaining word. Do not cancel
inverse letters in taking prefixes. The resulting counts are
\[
 \begin{array}{c|rrrrr|r}
 \text{length}&0&1&2&3&4&\text{total}\\ \hline
 \text{symbols}&1&28&85&25&23&162 .
 \end{array}
\]
For clarity, the count can be obtained by the following recursion.
Start a set with the empty word and the letters. For each word
with nonzero coefficient, insert it, remove the last letter and
repeat until a prefix already in the set is reached. The cumulative
sizes after the six commutations, the two clock differences with
their support equations, the digit partition and commutations,
the four equations in~\eqref{eq:cursor}, and finally
\eqref{eq:address}--\eqref{eq:acc} are \(41,65,93,101,162\).

Use one triangle for each nontrivial prefix product of length
at least two, multiplying the shorter prefix by the last letter.
Use the inverse relation once for each letter including both
orders when distinct. With the identity and identification
triangles this requires
\[
       1+2\cdot161+133+28=484
\]
triangles. Thus the projection count is
\(s=3+6\cdot162+484=1459\).
The affine equation count is
\(b=1+3\cdot162+484+37=1008\).
Keeping redundant equations is harmless. The table before
Theorem~\ref{thm:dilute} has
\[
          5s+10+10b=17\,385
\]
binary questions. This suffices for the three completeness
results with fixed marginals. With \(k=2\) the number becomes
\(31\cdot17\,385=538\,935\), and every distinct-question
probability lies in \([7/64,25/64]\).

An individual probability needs only the data for the two
questions involved. For instance, write a classical assignment
indicator as \((1+\xi_i)/2\) for independent fair
\(\xi_i\). Each ordinary indicator and each group expression
is a linear combination of a sign monomial and sign monomials
times at most one \(\xi_i\). To evaluate a product, cancel
squares. Its mean is zero if any \(\xi_i\) remains, and otherwise
zero unless no \(z_j\) remains or all four remain. The latter
two means are \(1\) and \(2\alpha-1\), respectively. This gives
direct access to the curve without enumerating assignments or
storing the entire table.

\paragraph{Two nearby tables.}
Here is an example with both answers known. Take two questions
with outcome indices \(0,1\) and \(2,3\), respectively.
Forbid \((0,0)\), which forces \(F_0=0\) and hence \(F_1=I\).
A second prohibition \((1,1)\) makes the game impossible even
in the commuting model. The alternative \((0,2)\) allows a
classical solution. The two parameters are the following base-16
fractions with zero tails, split at the second pair of additions.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Parameter & Digits after the radix point\\
\midrule
\(\theta_-\) & \texttt{0313241132211132224335\,\textcolor{ink}{\bfseries 132132}\,56}\\
\(\theta_+\) & \texttt{0313241132211132224335\,\textcolor{sea}{\bfseries 311322}\,56}\\
\bottomrule
\end{tabular}
\end{center}
The difference is \(122655/2^{108}<3.8\cdot10^{-28}\).
For any of the probability polynomials \(f\) on the curve,
\(f'(0)=-3f(0)+4f(1/2)-f(1)\), of absolute value at most
four since \(0\le f\le1\). The same bound holds at one and
hence throughout by affinity of \(f'\). Thus
\[
 p_{\theta_+}\in C_q^s,\qquad p_{\theta_-}\notin C_{\qc}^s,
 \qquad \|p_{\theta_+}-p_{\theta_-}\|_\infty<1.52\cdot10^{-27}.
\]
Arbitrarily many common leading zeros further decrease the distance.

One entry even recovers the parameter. Use the row
\(U^*DU-D-\theta I+H=0\) and its positive-sign group.
In passing to the \((1,2)\) blocks, write each \(T_{12}=2P-e_1-e_2\).
The unscaled row has coefficient \(\theta-1\) at \(e_1\),
and the sums of absolute coefficients at zero and one are
\(6\) and \(6\), respectively. Thus the coefficient at \(e_1\)
in the normalized row is \((\theta-1)/12\).
All coefficients in this row sum to zero. Let \(d_{1i}=s_1 f_i\)
be the product question for \(e_1\) and let \(H'\) be any new
question in this group. In the defining classical average
\(\mathbb E[f_i B_g(f)]=(\theta-1)/48\) by independence.
As \(\mathbb E[s_1z_1]=1/2\), we obtain
\[
       p(1,1\mid d_{1i},H')=\frac9{80}+\frac{\theta-1}{1920}.
\]
After using a second-basis function for each question in
Theorem~\ref{thm:dilute} with \(k=2\), this entry becomes
\((6551+\theta)/30720\). Thus the difference in a specified
entry is nonzero, even though it is below \(1.24\cdot10^{-32}\).

\paragraph{Where the quadratic terms occur.}
Before changing basis, just 40 questions carry all the
degree-two terms. Indeed \(\theta\) occurs in the two clock
differences and in \(CR=\theta R\) and
\(U^*CU=Z/2+\theta P_6\). Each gives two groups of five.
Every other ordinary or group expression is constant, so away
from these 40 rows and columns the table is fixed.

In fact all \(\binom{40}{2}=780\) unordered distinct pairs
among these questions have a nonzero quadratic term.
Write \(P(v)\) for the graph projection for the symbol \(v\)
in the first two corners. Up to a nonzero real factor, the
coefficient of \(\theta\) in each of these group expressions
is \(z_1\) times one of the following forms, evaluated on
the independent fair classical indicators for the named
projection variables:
\[
 f_{e_1}+f_{e_2}-2 f_{P(1)},\qquad
 f_{e_1}+f_{e_2}-f_{P(1)}-f_{P(v)},\qquad
              v\in\{u_R,u_{P_6}\}.
\]
Here \(u_R,u_{P_6}\) are the self-adjoint letters for the
two indicated projections. Each form has coefficient sum
zero. Pairwise expectations of products of the forms are
one quarter of the respective coefficient dot products.
These are strictly positive because the first two coefficients
agree and all other coefficients are nonpositive.
Since \(z_1^2=1\), none of the corresponding second-degree
coefficients vanishes in the group pair formulas. This also
covers distinct questions in the same group, where the
subtraction of the mean makes no change at degree two.

The change of basis with \(k=2\) takes each such pair to
\(16^2\) quadratic pairs, those using a second-basis function
on both sides. The other pairs have at most linear dependence.
Thus exactly \(199\,680\) unordered pairs have degree two in
that version. The padding of Section~\ref{sec:bias} preserves
this count since it multiplies each old pairing by a fixed
positive weight and adds constants before changing basis.

\paragraph{A smaller alternative.}
The counts above use both signs for every row. For the
basic construction of Theorem~\ref{thm:fixed}, keep only the
positive groups and add one more positive group for the row
\(B_*=-b^{-1}\sum_{g=1}^b B_g\).
Its coefficient norm is at most one by the triangle inequality.
Thus the same probability and Gram estimates apply, and each
solution satisfies the extra row. Conversely, compression to
the all-positive pattern makes every \(B_g(F')\) and
\(B_*(F')\) positive. Their weighted sum
\(\sum_g B_g(F')+bB_*(F')\) is zero, so each vanishes.
This uses \(5s+10+5(b+1)=12\,350\) questions before the
change of basis and \(382\,850\) at \(k=2\) without the
one-bias condition. All group marginals are still \(9/20\)
because the signed term has mean zero. Therefore the version
with a single exceptional marginal \(10/21\) from
Section~\ref{sec:bias} uses \(1+31(12\,350+22)=383\,533\)
questions, with the same bound \(25/336\) on the error of each
distinct-question entry from \(1/4\). The explicit
entries and variation counts above refer to the two-sign version.
\section{Quantitative estimates for the growing construction}
\label{sec:gapproof}
\begin{proof}[Proof of Theorem~\ref{thm:stable}]
Use the disjoint-question formulation of the games of
\cite[Theorem 12.6]{jnvwy}, without the promise transformations. Include every
pair involving any padded outcome among the prohibitions, so that
the loss estimate covers those outcomes as well. If necessary,
a padded outcome can be reassigned to a valid one after the
estimate without losing any winning event.
Write \(p\) for the table before Theorem~\ref{thm:dilute}.
Suppose a synchronous finite quantum table differs from \(p\)
by at most \(\eta\) in every entry. Put \(r=\sqrt\eta\) and
use the same projection notation as in the exact inverse,
now for the approximating finite tracial model.
The trace norms are \(\|T\|_j=\tau(|T|^j)^{1/j}\).
If an affine relation with coefficient sum in absolute value
\(b\), including the constant, holds among the target Gram
vectors, its defect has norm at most \(br\) in trace \(2\)-norm.
This follows by expanding its squared norm.

\paragraph{Approximate products.}
For \(U,V,J\) as in the product calculation of
Section~\ref{sec:parity},
\[
    \|(I-U)J\|_2^2,\ \|(I-V)J\|_2^2\le2\eta.
\]
Expanding \(\tau(JUVJ)\) around \(\tau(J)\) and bounding the
cross term by Cauchy--Schwarz yields
\(\lvert\tau(JUV)-\tau(J)\rvert\le6\eta\).
Since \(|\tau(UV)-\tau(J)|\le2\eta\),
\[
        \|UV-J\|_2^2\le14\eta,\qquad
        \|UV-VU\|_2\le8r .
\]
These bounds apply to every sign pair and every sign--answer
pair in \eqref{eq:ordinary}.

Take \(K=S_1S_2S_3S_4\), in the indicated order. Reordering the
eight factors of \(K^*K\) into equal adjacent pairs takes at
most 28 exchanges. Each changes the trace by at most \(8r\),
since the other factors are contractions. Replacing \(S_1S_2\)
and \(S_3S_4\) by their listed products costs at most \(8r\)
more. The target pairing of \(C_{12},C_{34}\) is \(\alpha/8\).
Consequently
\[
     \|K\|_2^2\ge\alpha/8-233r\ge\alpha/16
         \qquad\text{if }r\le\alpha/4096 .
\]
We impose this bound on \(r\) from now on.

\paragraph{The guards.}
For the all-positive pattern the target identity is
\[
       9I-2\sum_j S_j-F_i-F_{i'}=\sum_{l=1}^{10} H_{g,l}.
\]
Its defect has trace \(2\)-norm at most \(29r\).
For any answer \(F\) one has
\(\|(I-S_j)F K\|_2\le32r\), by moving the factor \(S_j\)
in \(K\) to the left through at most four factors.
Testing the identity on \(F_iK\), the positivity of its right
side gives
\[
 \|F_{i'}F_iK\|_2^2
 \le 2\sum_j\|(I-S_j)F_i K\|_2^2+29r
 \le8192r^2+29r\le31r .
\]
The defect term uses \(\|(F_iK)(F_iK)^*\|_2\le1\).
Exchange \(i,i'\) and move \(F_{i'}\) through the four factors
of \(K\). This yields
\[
                    \|F_i K F_{i'}\|_2
          \le\sqrt{31r}+32r\le7\sqrt r .
\]

\paragraph{Actual measurements.}
For one question let \(A=\sum_a F_{x,a}\). Its trace
\(2\)-norm error from \(I\) is at most \((m+1)r\).
Write \(R=A^{-1/2}\) on the support of \(A\), zero on the
kernel. The positive operators \(R F_{x,a}R\) sum to the
support projection. Add the kernel projection to the first
outcome, forming a positive operator-valued measurement \(E_{x,a}\).
Since \(F=F_{x,a}\le A\), \(\|RF\|_\infty\le1\) and
\[
 \|F-RF\|_2=\|(\sqrt A-I)RF\|_2
 \le\|\sqrt A-I\|_2\le\|A-I\|_2 .
\]
Comparing \(RF(RF)^*\) with \(FF^*\) and bounding the kernel
projection by the same error gives
\(\|E_{x,a}-F_{x,a}\|_2\le3(m+1)r\).

Use the vectorization of \(K\) with this trace, divided by
\(\|K\|_2\), as a shared state. Explicitly, in the direct sum
write \(\tau=\sum_b\lambda_b\tr_b\) with ordinary matrix traces.
Take the superposition of the block vectors
\(\sqrt{\lambda_b}\operatorname{vec}(K_b)/\|K\|_2\) on matching
blocks, with Alice measuring \(E_i\) and Bob its counterpart's
transpose. Every forbidden pair then has probability at most
\[
 \frac{\tau(K^*E_i K E_{i'})}{\|K\|_2^2}
 \le\frac{16}{\alpha}\big(49r+6(m+1)r\big)
 \le\frac{880(m+1)r}{\alpha}.
\]
Here replacing the two effects by projections costs at most
\(6(m+1)r\) in the numerator by Cauchy--Schwarz. The remaining
term is \(\|F_i K F_{i'}\|_2^2\).
For each tested question pair there are at most \(m^2\) losing
answers. Thus
\[
             \eta\le\eta_0:=
       \left(\frac{\alpha}{4096 m^2(m+1)}\right)^2
\]
would give a finite tensor strategy of loss below \(1/2\).
On nonhalting this contradicts soundness, which applies even to
strategies without synchrony. The distance to the synchronous
finite class, hence also to its closure, is at least \(\eta_0\).

Choose \(h\) for the prescribed \(\delta\) as in
Theorem~\ref{thm:dilute}. Its stable inverse gives a distance
lower bound \((\eta_0/[4N(1+h)^3])^2\) for the transformed table.
Since \(h\) is fixed and the number of questions is at least
\(nm\), the result follows. On halting the forward constructions
give exact finite membership.
\end{proof}

\paragraph{Removing the synchrony restriction on approximants.}
The distance bound also holds with an inverse polynomial loss
if the approximating finite tensor strategies may be arbitrary.
For context see
Vidick \cite{vidick} and
Marrakchi and de la Salle \cite{mdl}
on almost synchronous correlations. Here is a direct binary
estimate using spectral projections. If a finite quantum
correlation \(r\) is within \(0\le\eta\le1\) entrywise of any
synchronous binary probability table \(p\), there is a
synchronous finite quantum correlation within \(5\sqrt\eta\)
of \(p\), independently of the number of questions.

Use projective measurements after local dilation and a pure
state with diagonal Schmidt matrix \(D\ge0\), padding local
dimensions with zeros if necessary. Here
\(\operatorname{Tr}(D^2)=1\) and the norms in the argument
are unnormalized Schatten norms. For outcome index \(i=(x,a)\)
write \(P_i\) for Alice's projection and \(Q_i\) for the transpose
of Bob's in the Schmidt bases. Then
\[
 r_{ij}=\operatorname{Tr}(D P_i D Q_j),\qquad
 \|P_iD-DQ_i\|_2^2\le2\eta ,
\]
since the second expression equals the disagreement probability
on \(x,x\). In particular \(\|[D,P_i]\|_2\le2\sqrt\eta\).
To see this, for nonnegative \(s,t\) and complex \(u,v\),
\[
 |tu-sv|^2+|su-tv|^2\ge(s-t)^2|u|^2 .
\]
Minimizing over \(v\) gives this inequality. Apply it entrywise
to \(P_iD-DQ_i\) and its adjoint, taking \(s,t\) to be the
two diagonal entries of \(D\).

For \(0<z\le1\) set \(R_z=\one_{[z,\infty)}(D^2)\),
\(E_i=R_zP_iR_z\), suppressing \(z\) on the effects.
Use \(\int_0^1R_z\,dz=D^2\). For the diagonal entries \(d_j\)
of \(D\) we have
\[
 \Delta_i=\int_0^1 \operatorname{Tr}(E_i-E_i^2)\,dz
   =\tfrac12\sum_{j,l}|d_j^2-d_l^2|\,|(P_i)_{jl}|^2
   \le \|[D,P_i]\|_2 .
\]
Indeed the integrand is \(\|(I-R_z)P_iR_z\|_2^2\).
For the bound apply Cauchy--Schwarz and use
\(\sum_{j,l}(d_j+d_l)^2|(P_i)_{jl}|^2\le4\)
by the projection identity.

On the range of each \(R_z\), for each question take a uniform
random spectral threshold in \([0,1]\) on its yes effect, using
the complementary projection for no. Use independent thresholds
for different questions. The expected projection for outcome
\(i\) is \(E_i\). Take normalized matrix traces with weights
\(\operatorname{Tr}(R_z)\,dz\), dropping zero ranges, and average
also over the thresholds. This is a finite convex combination
because both the ranges and the spectral projections take only
finitely many values. It gives a synchronous finite tracial table.
For distinct questions its entry is precisely
\(\int_0^1\operatorname{Tr}(E_i E_j)\,dz\). Its difference from
\(\operatorname{Tr}(D^2 P_iP_j)\) is at most
\(\sqrt{\Delta_i\Delta_j}\), by inserting \(I-R_z\) between
the two projections and applying Cauchy--Schwarz first in the
trace and then in the integral. Replacing \(P_jD\) by \(DQ_j\)
costs at most \(\sqrt{2\eta}\), using \(\|DP_i\|_2\le1\),
and gives \(r_{ij}\). Thus the total error from the target
is at most \(\eta+2\sqrt\eta+\sqrt{2\eta}\).
On equal questions the new answers agree, with marginals
\(\operatorname{Tr}(D^2P_i)\) equal to Alice's, hence within
\(2\eta\) of the target. This proves the estimate.
Consequently a lower bound \(b\le1\) on distance to synchronous
finite quantum tables gives the bound \(b^2/25\) for arbitrary
finite quantum tables and their closure.

\end{document}